\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb,amsmath,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem}
\usepackage{booktabs,array,tabularx}
\usepackage{xcolor}
\usepackage{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.markings}
\usepackage[noadjust]{cite}
\usepackage[backref=page]{hyperref}
\definecolor{linkblue}{RGB}{0,72,186}
\definecolor{ink}{RGB}{40,40,40}
\definecolor{tealblue}{RGB}{0,110,140}
\definecolor{rust}{RGB}{180,80,30}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={Understanding the Grand Riemann Hypothesis: An Introduction to Arithmetic Tensor Curves},pdfauthor={Tokuhiro Eto}}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}
\crefformat{section}{#2\S#1#3}\crefformat{subsection}{#2\S#1#3}
\crefrangeformat{section}{#3\S\S#1#4--#5#2#6}\crefrangeformat{subsection}{#3\S\S#1#4--#5#2#6}
\crefmultiformat{section}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\crefmultiformat{subsection}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\crefformat{equation}{#2(#1)#3}
\Crefmultiformat{section}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\Crefmultiformat{subsection}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\Crefformat{section}{#2\S#1#3}\Crefformat{subsection}{#2\S#1#3}\Crefformat{equation}{#2(#1)#3}
\renewcommand*{\backrefalt}[4]{\ifcase #1 \or\ (Cited on p.~#2.)\else\ (Cited on pp.~#2.)\fi}
\setlist{itemsep=1pt,topsep=3pt}
\AddToHook{env/table/begin}{\setlength{\extrarowheight}{2.5pt}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\tikzset{
 cons/.style={-{Stealth[length=2mm]},draw=ink!80},
 hop/.style={-{Stealth[length=1.7mm]},tealblue,semithick,shorten >=2.5pt,shorten <=2.5pt},
 flow/.style={tealblue,semithick,postaction={decorate},decoration={markings,mark=at position 0.3 with {\arrow{Stealth[length=1.8mm]}}}},
 nt/.style={font=\footnotesize,align=center}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cH}{\mathcal{H}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\lean}[1]{\texttt{#1}}

\begin{document}
\sloppy
\title[Understanding the grand Riemann hypothesis]{Understanding the Grand Riemann Hypothesis\\[4pt] {\normalfont\large An Introduction to Arithmetic Tensor Curves}}
\author{Tokuhiro Eto}
\address{INSA Lyon, Universit\'{e} Claude Bernard Lyon 1, CNRS, Centrale Lyon,
  Universit\'{e} Jean Monnet, ICJ UMR5208,
 69622 Villeurbanne, France}
\email{eto@math.univ-lyon1.fr}

\begin{abstract}
How can the cost of sharing information lead to a geometry of prime numbers? In a series of preprints dated December 30, 2026, OpenAI starts from a price for tensors whose indices are held at different points of a Euclidean space. From this price the authors construct, for every number field, an ``arithmetic tensor curve'': a space with a flow on which each prime is a closed orbit, and with bundles that have a rank and a degree. They deduce from it the Riemann hypothesis for the standard $L$-functions of all unitary cuspidal automorphic representations of $\mathrm{GL}_n$.
This paper explains how the curve grows out of arithmetic tensor geometry, and how it is used. The ordinates of the zeros do turn out to be the spectrum of a self-adjoint operator, but that is not what puts the zeros on the critical line; a positivity property of ranks and degrees does, once the case of Dedekind zeta functions is known. We also compare the arithmetic condition on the price with the modular flats of arithmetic tensor geometry, which it implies in the plane, and the proof as a whole with that of an anonymous Lean library.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Prime numbers thin out at a regular rate, and the Riemann hypothesis says how regular: the number of primes up to $X$ differs from the logarithmic integral $\int_2^X\dd t/\log t$ by at most a constant times $\sqrt X\log X$. In Riemann's translation this is a statement about the zeros of one analytic function. All nontrivial zeros of $\zeta(s)$ should lie on the line $\Re s=\frac12$.

Primes carry more information than their size. An elliptic curve over $\Q$ has a certain number of points modulo each $p$; a modular form has a coefficient $a_p$; a prime $p$ splits in a number field in one way or another. Each of these sequences is packed into an $L$-function, and for each of them one expects the same thing: the nontrivial zeros lie on a line, and averages of the sequence over primes have errors of square-root size, up to logarithms. The \emph{grand Riemann hypothesis} says this for all $L$-functions $L(s,\pi)$ which arise from the basic building blocks of the theory, the unitary cuspidal automorphic representations $\pi$ of $\GL_n$ over a number field $F$. Unitarity normalizes $L(s,\pi)$ so that the line is $\Re s=\frac12$ for every $\pi$, and the nontrivial zeros are those which remain when the function is completed by its factors at infinity (\cref{subsec:statement}).

In December 2026 two texts claimed to prove it. One is a series of 39 papers by OpenAI with the common title \emph{The arithmetic tensor curve} \cite{ATC-Guide}; some of its results, among them the grand Riemann hypothesis, have also been formalized in the proof language Lean \cite{OAI-GRH-LEAN}. The other is an anonymous Lean library \cite{GLN}. Both begin in an unexpected place, with an inequality about tensors. This paper explains the first, and asks how it is related to the second and to the arithmetic tensor geometry from which it came.

\subsection*{The geometric problem}
There is one setting in which the location of the zeros is understood. Replace $\Q$ by the function field of a curve $C$ over a finite field $\F_q$. The primes become the closed points of $C$. The Frobenius map permutes the geometric points, a closed point is one of its orbits, and the zeros come from its eigenvalues on the cohomology of $C$. They lie where they should because of an inequality for intersection numbers on the surface $C\times C$. This is Weil's proof \cite{Weil1948}, and it uses three things: orbits, a spectrum, and positivity.

For $\Q$ the zeta function looks as if the same picture were behind it, but the space is missing. Nor can it simply be a curve with a Frobenius map. Over $\F_q$ all orbits have lengths which are multiples of $\log q$. For the primes of $\Q$ the lengths ought to be $\log2,\log3,\log5,\dots$, and these have no common unit (\cref{fig:frobenius}). What is needed is a space with a \emph{flow}, and on it some form of geometry with sections, degrees and a positivity statement.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
 \begin{scope}[shift={(-2.2,2.9)}]
  \foreach \a in {90,210,330}{\draw[hop] (\a:0.62) to[bend left=32] (\a+120:0.62);}
  \foreach \a in {90,210,330}{\fill[ink] (\a:0.62) circle(1.7pt);}
  \node[nt] at (0,-0.95) {a point of degree $3$:\\ Frobenius jumps};
 \end{scope}
 \node[font=\small\bfseries,anchor=west] at (0,4.15) {the projective line over $\mathbb F_2$};
 \draw[-{Stealth[length=2mm]},ink!70] (0,2.3)--(12.15,2.3) node[above=2pt] {time};
 \draw[ink!70] (2.322,2.38)--(2.322,2.22);
 \fill[tealblue] (2.322,2.580) circle(2pt);
 \fill[tealblue] (2.322,2.800) circle(2pt);
 \fill[tealblue] (2.322,3.020) circle(2pt);
 \node[below] at (2.322,2.2) {$\log2$};
 \draw[ink!70] (4.644,2.38)--(4.644,2.22);
 \fill[tealblue] (4.644,2.580) circle(2pt);
 \node[below] at (4.644,2.2) {$2\log2$};
 \draw[ink!70] (6.966,2.38)--(6.966,2.22);
 \fill[tealblue] (6.966,2.580) circle(2pt);
 \fill[tealblue] (6.966,2.800) circle(2pt);
 \node[below] at (6.966,2.2) {$3\log2$};
 \draw[ink!70] (9.288,2.38)--(9.288,2.22);
 \fill[tealblue] (9.288,2.580) circle(2pt);
 \fill[tealblue] (9.288,2.800) circle(2pt);
 \fill[tealblue] (9.288,3.020) circle(2pt);
 \node[below] at (9.288,2.2) {$4\log2$};
 \draw[ink!70] (11.610,2.38)--(11.610,2.22);
 \fill[tealblue] (11.510,2.580) circle(2pt);
 \fill[tealblue] (11.510,2.800) circle(2pt);
 \fill[tealblue] (11.510,3.020) circle(2pt);
 \fill[tealblue] (11.710,2.580) circle(2pt);
 \fill[tealblue] (11.710,2.800) circle(2pt);
 \fill[tealblue] (11.710,3.020) circle(2pt);
 \node[below] at (11.610,2.2) {$5\log2$};

 \begin{scope}[shift={(-2.2,0.2)}]
  \draw[flow] (0,0) circle (0.62); \fill[ink] (0.62,0) circle(1.7pt);
  \node[nt] at (0,-1.12) {the prime $p$: a flow\\ returns after time $\log p$};
 \end{scope}
 \node[font=\small\bfseries,anchor=west] at (0,0.95) {the field $\mathbb Q$};
 \draw[-{Stealth[length=2mm]},ink!70] (0,-0.2)--(12.15,-0.2) node[above=2pt] {time};
 \fill[rust] (2.322,0.05) circle(2pt); \draw[ink!70] (2.322,-0.12)--(2.322,-0.28);
 \node[above] at (2.322,0.08) {$2$};
 \fill[rust] (3.680,0.05) circle(2pt); \draw[ink!70] (3.680,-0.12)--(3.680,-0.28);
 \node[above] at (3.680,0.08) {$3$};
 \fill[rust] (5.392,0.05) circle(2pt); \draw[ink!70] (5.392,-0.12)--(5.392,-0.28);
 \node[above] at (5.392,0.08) {$5$};
 \fill[rust] (6.519,0.05) circle(2pt); \draw[ink!70] (6.519,-0.12)--(6.519,-0.28);
 \node[above] at (6.519,0.08) {$7$};
 \fill[rust] (8.033,0.05) circle(2pt); \draw[ink!70] (8.033,-0.12)--(8.033,-0.28);
 \node[above] at (8.033,0.08) {$11$};
 \fill[rust] (8.593,0.05) circle(2pt); \draw[ink!70] (8.593,-0.12)--(8.593,-0.28);
 \node[above] at (8.593,0.08) {$13$};
 \fill[rust] (9.491,0.05) circle(2pt); \draw[ink!70] (9.491,-0.12)--(9.491,-0.28);
 \node[above] at (9.491,0.08) {$17$};
 \fill[rust] (9.864,0.05) circle(2pt); \draw[ink!70] (9.864,-0.12)--(9.864,-0.28);
 \node[above] at (9.864,0.08) {$19$};
 \fill[rust] (10.504,0.05) circle(2pt); \draw[ink!70] (10.504,-0.12)--(10.504,-0.28);
 \node[above] at (10.504,0.08) {$23$};
 \fill[rust] (11.280,0.05) circle(2pt); \draw[ink!70] (11.280,-0.12)--(11.280,-0.28);
 \node[above] at (11.210,0.08) {$29$};
 \fill[rust] (11.504,0.05) circle(2pt); \draw[ink!70] (11.504,-0.12)--(11.504,-0.28);
 \node[above] at (11.624,0.08) {$31$};
 \draw[rust] (4.644,-0.45) circle(1.8pt);
 \draw[rust] (6.966,-0.45) circle(1.8pt);
 \draw[rust] (9.288,-0.45) circle(1.8pt);
 \draw[rust] (11.610,-0.45) circle(1.8pt);
 \draw[rust] (7.361,-0.45) circle(1.8pt);
 \draw[rust] (11.041,-0.45) circle(1.8pt);
 \draw[rust] (10.783,-0.45) circle(1.8pt);
\end{tikzpicture}
\caption{The first obstacle. Return times up to $\log32$, drawn to scale. Above, each dot is a closed point of the projective line over $\mathbb F_2$, placed at the length of its Frobenius orbit: all lengths are multiples of $\log 2$. Below, each dot is a prime, placed at $\log p$; circles mark the later returns $j\log p$, $j\ge2$. These times have no common unit, so they are not the orbit lengths of a map that advances time by a fixed step. A flow with real time is not restricted in this way.}\label{fig:frobenius}
\end{figure}

\subsection*{The construction in brief}
Suppose several people at different places each hold one index of an array of numbers. What does it cost to produce the array, if sending an index with $r$ values over the distance $d$ costs $d\log r$? For a matrix, with two people, the answer is the distance times the logarithm of the rank. So a price is a generalization of rank which knows about positions. The arithmetic enters with a further condition: if an integral array is replaced by its small residues modulo a power of $2$, the price must not rise by much. \emph{Arithmetic tensor geometry} (ATG) is the study of such functions. It was the basis of OpenAI's earlier proof of the Riemann hypothesis for Dedekind zeta functions \cite{OAI-ERH}, which we described in \cite{Eto-ERH}.

What has this to do with a curve? On a curve, a line bundle has a degree, a space of sections has a dimension, and the two control each other: a section of a bundle of small degree cannot vanish at many points. One can try to keep this calculus and do without the curve. The price provides a notion of rank for objects built from arrays, and its behaviour at the different places of $F$ provides a degree. One obtains objects which behave like vector bundles, and among them spaces which behave like spaces of sections. Conditions on these sections can be moved about; the motions form a group $\R\times K$ with $K$ compact. Only then is a \emph{position} defined, as something at which all sections can be evaluated. The \emph{arithmetic tensor curve} $\cC_F$ is the space of positions modulo a subgroup of $K$, together with the sections and degrees from which it was made. Each place of $F$ becomes an orbit of the flow, and a finite place with residue field of order $q_v$ returns after the time $\log q_v$.

That a space can be recovered from its sections is familiar: a projective curve is determined by its homogeneous coordinate ring. Here, however, no ring of functions is given at the start. Ranks are real numbers, degrees come from a price, and the space is the last thing to appear. This order is the thread through the present paper. \Cref{fig:chain} follows it backwards, from the zeros to the price, and shows which question each concept answers.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
 st/.style={rectangle,rounded corners=2pt,draw=ink!45,fill=ink!3,align=center,text width=3.1cm,minimum height=.95cm,execute at begin node={\hyphenpenalty=10000},inner sep=3pt},
 ge/.style={st,draw=tealblue,fill=tealblue!7},
 ar/.style={st,draw=rust,fill=rust!6},
 ob/.style={align=center,text width=3.5cm,execute at begin node={\hyphenpenalty=10000},text=ink!85,font=\footnotesize\itshape}]
 \foreach \x/\n/\o/\c in {0/a1/{the zeros of $L(s,\pi)$ should be a spectrum}/{coefficient\\ (local system) $V_\pi$},
   4.05/a2/{which operator belongs to a prime?}/{closed orbits and their stabilizers},
   8.1/a3/{where do the orbits lie?}/{positions $Y$, curve $\mathcal C_F=[K_F\backslash Y]$},
   12.15/a4/{a position must be seen by something}/{sections, and the motions of their zeros}}{
  \node[ge] (\n) at (\x,0) {\c};
  \node[ob,above=2pt] at (\n.north) {\o};}
 \foreach \x/\n/\o/\c/\s in {12.15/b1/{sections must be counted}/{bundles with real rank and degree}/ge,
   8.1/b2/{many conditions at once: families of matrices}/{price of a tensor placed in space}/st,
   4.05/b3/{congruent tensors may have different prices}/{admissibility: a test modulo $2^a$}/ar,
   0/b4/{is there such a price?}/{arithmetic tensor geometry}/ar}{
  \node[\s] (\n) at (\x,-1.75) {\c};
  \node[ob,below=2pt] at (\n.south) {\o};}
 \foreach \a/\b in {a1/a2,a2/a3,a3/a4,a4/b1,b1/b2,b2/b3,b3/b4}{\draw[cons] (\a)--(\b);}
\end{tikzpicture}
\caption{Working backwards from the zeros. Each question (italic) calls for the concept in the next box. The construction itself runs against the arrows, from the lower left to the upper left. Lower row: \cref{sec:price} and \cref{subsec:systems}. Upper row, from right to left: \cref{subsec:sections,subsec:motions,subsec:stack,subsec:orbits} and \cref{subsec:cuspidal}. What is deduced from what is shown in \cref{fig:logic}.}\label{fig:chain}
\end{figure}

\subsection*{What places the zeros on the line?}
It has long been suggested that the zeros should be the eigenvalues of a self-adjoint operator, because such eigenvalues are real. The series contains such an operator. It is the generator of the flow on a Hilbert space of ``harmonic forms'', and its eigenvalues are the ordinates of the zeros, with multiplicity. It is tempting to read this as the reason for the theorem. In the order of the proof it is not.

The zeros are found by counting. If one imposes vanishing conditions on sections, the rank of what remains depends only on how many conditions there are, but its degree depends on where they are. Two conditions interact when they are separated by the time $\log p$, for a prime $p$. Hence the degree contains a sum over primes, and a positivity property of ranks and degrees keeps this sum from growing. A zero off the line would make it grow. This settles the location. The Hilbert space comes afterwards and explains what the multiplicities are dimensions of. Nor does the curve prove everything from nothing: the case of Dedekind zeta functions is an input, known by other means.

To reach $L(s,\pi)$ one must still find, for each $\pi$, a local system $V_\pi$ on the curve with the same $L$-function. This is the longest step of the series.

\subsection*{Main findings}
\emph{The zeros are located before there is a space.} This holds for the Euler products of \emph{marked levels}, for instance those attached to finite Galois extensions of $\Q$ and to elliptic curves over $\Q$: rank, degree, sections and the flow suffice for the formula that locates their zeros. For a general cuspidal $\pi$ the space is needed. Positions and the quotient enter in the local factors at ramified places and in the construction of $V_\pi$. \Cref{sec:price,sec:curve} explain the construction from this point of view.

\emph{Location and spectrum are separate theorems with separate inputs.} \Cref{sec:zeros} takes the proof apart and records, for each of its statements, what it is deduced from and where the earlier theorems on Dedekind zeta functions and Artin $L$-functions are used (\cref{tab:depend}).

\emph{The arithmetic condition is at least as strong as the one used in ATG.} In \cite{Eto-ITK} ATG is described through functions on tensors placed in a plane, called flats, and the arithmetic ones among them are called modular. We show that every admissible price restricts to a modular flat (\cref{prop:admmod}). The proof is a variant of an argument of Nilsson \cite{Nilsson-PR}. Whether the converse holds is not known to us.

\emph{The anonymous library starts close by and then goes another way.} Its first theorem concerns two crossing wires. Roughly, they cannot be put together from a small number of networks whose diagonal bonds carry very little, even if the networks are only approximated, by integral tensors. A weak form of this can be read off from a Euclidean price in a few lines. The zeros, however, are excluded there by a different kind of positivity (\cref{sec:gln}).

\emph{The curve may depend on the price.} The theorems about $L$-functions do not. \Cref{sec:choice} sorts out which objects are known to agree for different prices.

\subsection*{Scope and conventions}
The results surveyed here are from preprints that, as of January 1, 2027, have not been refereed. Our aim is to explain their mathematical structure rather than to provide an independent verification. No familiarity with tensor geometry or with \cite{Eto-ERH,Eto-ITK} is assumed.

Throughout, $F$ is a number field, $v$ a place, $q_v$ the order of the residue field at a finite $v$, and $\log$ the natural logarithm. Frobenius is arithmetic unless the contrary is said. An index of a tensor is called a leg in most of the sources, and the point at which it is held a site. References to OpenAI papers are to the commit given in the bibliography, and their dates are those printed on them.
\section{The Grand Riemann Hypothesis and the geometric problem}\label{sec:problem}

\subsection{The statement}\label{subsec:statement}
Let $F$ be a number field with adele ring $\A_F$, and let $\pi=\bigotimes_v\pi_v$ be a unitary cuspidal automorphic representation of $\GL_n(\A_F)$. At almost every finite place $v$, with residue field of order $q_v$, the component $\pi_v$ is determined by a semisimple conjugacy class $A_v\subset\GL_n(\C)$, and the local factor is
\[
 L_v(s,\pi)=\det(1-q_v^{-s}A_v)^{-1}.
\]
For $n=1$, $\pi$ is a Hecke character and $A_v$ its value at $v$. For $n=2$ and $F=\Q$, $\pi$ is generated, up to a twist by $|\det|^{\ii u}$, by a cuspidal newform with first coefficient $1$; if this is holomorphic of weight $k$ with coefficients $a_p$, then for the untwisted representation $\tr A_p=a_pp^{-(k-1)/2}$ and $|\det A_p|=1$ for $p$ not dividing the level. Maass forms are the other case. In general $\pi$ is an irreducible constituent of the space of cusp forms on $\GL_n(F)\backslash\GL_n(\A_F)$ which transform under the center by a fixed unitary character and are square-integrable modulo the center. The \emph{Ramanujan conjecture} says that the eigenvalues of $A_v$ have absolute value one; $\pi_v$ is then called tempered, and there is a corresponding notion at the other places.

The remaining finite places have local factors of degree at most $n$, and the infinite places give a product $G_\pi(s)$ of gamma factors. With $L_\pi$ the product over the finite places and $Q_\pi=|D_F|^n\prod_vq_v^{a(\pi_v)}$, where $D_F$ is the discriminant and $a(\pi_v)$ the conductor exponent, the completed $L$-function is
\begin{equation}\label{eq:completed}
 \Lambda_\pi(s)=Q_\pi^{s/2}\,G_\pi(s)\,L_\pi(s).
\end{equation}
By Godement and Jacquet \cite{GodementJacquet1972}, $\Lambda_\pi$ continues to $\C$, is entire unless $n=1$ and $\pi=|\cdot|^{\ii b}$, and satisfies $\Lambda_\pi(s)=\epsilon_\pi\Lambda_{\pi^\vee}(1-s)$. This is the \emph{unitary normalization}: the symmetry axis is $\Re s=\frac12$ for every~$\pi$.

\begin{quote}
\emph{Grand Riemann Hypothesis.} For all $F$, $n$ and $\pi$ as above, every zero of $\Lambda_\pi$ has real part $\frac12$.
\end{quote}

It is stated for the completed function because $\Lambda_\pi$ has no trivial zeros. The trivial zeros of $L_\pi$ cancel poles of $G_\pi$, and their location is a question about $\pi_v$ at infinite places. If some such $\pi_v$ were not tempered, some of them could have positive real part, so for $L_\pi$ itself the statement ``all zeros with $\Re s>0$ lie on the line'' would also contain a case of the Ramanujan conjecture.

\emph{The family of hypotheses.} For $n=1$ and $\pi$ trivial, $L_\pi$ is the Dedekind zeta function $\zeta_F$, and for $F=\Q$ it is $\zeta$. The names used for the intermediate statements vary. The papers discussed here use them as follows:
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
hypothesis & functions & case\\
\midrule
Riemann hypothesis (RH) & $\zeta(s)$ & $F=\Q$, $n=1$, $\pi=1$\\
extended (ERH) & $\zeta_F(s)$, all $F$ & $n=1$, $\pi=1$\\
generalized (GRH) & Hecke $L$-functions of unitary characters & $n=1$\\
grand & standard $L$-functions of cuspidal $\pi$ & all $n$, $F$\\
\bottomrule
\end{tabular}
\end{center}
Each row contains the previous one. Elsewhere ``generalized'' often refers to Dirichlet $L$-functions only, and ``grand'' is sometimes used for a wider class of $L$-functions. We always mean the statement above, for which Paper~VII refers to \cite{IwaniecSarnak2000} (see also \cite[p.~3]{Sarnak2004}), and write ``grand'' in full.

\subsection{What the curve does over a finite field}\label{subsec:ff}
We make the picture of the introduction precise, since the later sections refer to its three parts. Let $C$ be a smooth projective geometrically connected curve of genus $g$ over $\F_q$, and $\overline C$ its base change to $\overline\F_q$. Three facts give the Riemann hypothesis for $C$.

\emph{(i) Points are orbits.} A closed point of degree $d$ is an orbit of length $d$ of the $q$-power Frobenius on the geometric points. Hence $\#C(\F_{q^m})=\sum_{\deg v\mid m}\deg v$, and the Euler product over closed points is a generating function for fixed points of the powers of one map.

\emph{(ii) Zeros are eigenvalues.} The trace formula
\begin{equation}\label{eq:lefschetz}
 \sum_{\deg v\mid m}\deg v=1+q^m-\tr\bigl(\Phi^m\mid H^1(\overline C)\bigr)
\end{equation}
identifies the inverse roots of the numerator of the zeta function with the eigenvalues $\alpha$ of Frobenius on a space of dimension $2g$. One $\alpha$ gives infinitely many zeros, all solutions of $q^s=\alpha$.

\emph{(iii) Positivity on the square.} On the surface $C\times C$ every divisor $D$ with degrees $a,b$ over the two factors satisfies $D^2\le2ab$. Applied to the combinations $x\Delta+y\Gamma$ of the diagonal and the graph of the $m$th power of Frobenius, for which
\[
 (x\Delta+y\Gamma)^2-2(x+y)(x+q^my)=-2\bigl(gx^2+(q^m+1-\#C(\F_{q^m}))xy+gq^my^2\bigr),
\]
it gives $|\#C(\F_{q^m})-q^m-1|\le2gq^{m/2}$ for all $m$. With \eqref{eq:lefschetz} this forces $|\alpha|\le q^{1/2}$ for all $\alpha$, and the functional equation gives equality. This is Weil's proof \cite{Weil1948}.

The three facts are logically separate. (i) and (ii) say what the zeros \emph{are}, including their multiplicities; (iii) says where they lie. A geometric approach over number fields seeks a substitute for each.

\subsection{Why a new object is needed}\label{subsec:whycurve}
For $\Re s>1$, $-\zeta'/\zeta(s)=\sum_{p,j}(\log p)\,\ee^{-sj\log p}$ is the Laplace transform of point masses at the times $j\log p$. For a smooth function $h$ with compact support in $(0,\infty)$ put $\widehat h(z)=\int_0^\infty h(x)\ee^{zx}\,\dd x$. Then Riemann's explicit formula, in Weil's form \cite{Weil1952}, reads
\begin{equation}\label{eq:explicit}
 \sum_p\sum_{j\ge1}\frac{\log p}{p^{j/2}}\,h(j\log p)+\int_0^\infty\frac{\ee^{-x/2}h(x)}{1-\ee^{-2x}}\,\dd x
 =\widehat h(-\tfrac12)+\widehat h(\tfrac12)-\sum_{\rho}\widehat h(\rho-\tfrac12),
\end{equation}
where $\rho$ runs over the nontrivial zeros of $\zeta$ with multiplicity. The right-hand side has the shape of \eqref{eq:lefschetz}: an alternating trace $\tr H^0-\tr H^1+\tr H^2$, for an operator that acts on $H^0$ and $H^2$ by the exponents $0$ and $1$ and on $H^1$ by the exponents $\rho$, normalized by the factor $\ee^{-x/2}$. The left-hand side has the shape of a fixed-point count, in which the prime $p$ returns at the times $\log p,2\log p,\dots$.

\emph{A flow.} The return times $\log p$ are linearly independent over $\Q$, so the operators whose traces we seek form a one-parameter group and are not powers of one map. Deninger \cite{Deninger1998} proposed that $\Spec\OO_F$, completed at infinity, should have an associated space with an $\R$-action in which each finite place $v$ is a closed orbit of length $\log q_v$ and infinite places are fixed points, and whose cohomology in degrees $0,1,2$ gives the completed zeta function of $F$ as an alternating product of regularized determinants.

\emph{A square.} Weil's positivity uses a surface on which the two coordinates move independently. But $\Spec\Z\times\Spec\Z=\Spec\Z$; there is no base below $\Z$ over which to form a product. Manin asked for a geometry with ``absolute'' Cartesian powers of $\Spec\Z$ \cite{Manin1995}. Arakelov geometry supplies degrees and intersection numbers that take the infinite places into account, for varieties over $\Spec\OO_F$, but it leaves the base as it is. Connes's approach through the adele class space \cite{Connes1999} starts from the spectral side of \eqref{eq:explicit}.

\emph{A Hilbert space, and what it would prove.} The Hilbert--P\'olya idea is to realize the numbers $(\rho-\frac12)/\ii$ as the spectrum of a self-adjoint operator. Deninger's version \cite{Deninger2010} takes the generator of the flow on $H^1$ and the metric from a height pairing. By itself, self-adjointness says only that the spectrum of the operator is real. For a proof one has to know that \emph{every} zero occurs, and this is a comparison of the operator with the Euler product, for which \eqref{eq:explicit} or a substitute must be proved geometrically. Conversely, once all $\rho$ are known to lie on the line, a diagonal operator with the right spectrum can be written down without any geometry. What one wants is a space, defined without reference to the zeros, on which the operator, the metric and the count of zeros can all be found.

So three things are required of a ``curve'' for $F$: closed orbits with the local structure of the places of $F$; sections and powers on which something like (iii) can be proved; and coefficients, in order to go beyond $\zeta_F$ to the $L$-functions of \cref{subsec:statement}.
\section{From arithmetic tensor geometry to the tensor price}\label{sec:price}

Why should the construction of a curve begin with tensors? The basic estimate for curves compares two numbers: how often a section vanishes, and how large the degree is. Over a number field the simplest estimate of this kind concerns matrices. The rank of an integral matrix limits how closely the matrix can be approximated, at a prime and at infinity, by matrices of smaller rank; we shall see this in \eqref{eq:minor}. But if conditions at many places are imposed on one space of sections, one has to treat whole families of matrices at the same time. A family of matrices is an array with three or more indices, and for such arrays rank has no single replacement. One has to choose a substitute, and the choice must remember which indices belong together. This is the role of positions.

\subsection{The price of a placed tensor}\label{subsec:price}
\emph{Two sites.} Let $T$ be a nonzero matrix over $\Q$, its row index held at a point $x$ and its column index at $y$. Row operations at $x$ and column operations at $y$ are free; sending one index with $r$ values over a distance $d$ costs $d\log r$. Since $T$ factors through a space of dimension $\rank T$ and no smaller one, its price is
\begin{equation}\label{eq:twosite}
 H(T)=|x-y|\,\log\rank T .
\end{equation}
It is additive under tensor products, and proportional to the distance (\cref{fig:price}(a)).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
 \begin{scope}
  \draw[tealblue,line width=1.3pt] (0,0.6)--(3,0.6);
  \fill[ink] (0,0.6) circle(1.8pt) node[above=2pt]{$x$} (3,0.6) circle(1.8pt) node[above=2pt]{$y$};
  \node[below,tealblue] at (1.5,0.55) {length $d$};
  \node[nt] at (1.5,-1.0) {(a) a matrix $T$:\\ $H=d\,\log\operatorname{rank}T$};
 \end{scope}
 \begin{scope}[xshift=5.0cm]
  \coordinate (a) at (0,0); \coordinate (b) at (1.9,0); \coordinate (c) at (0.95,1.645);
  \draw[ink!30,dashed] (a)--(c);
  \draw[rust,line width=1.3pt] (a)--(b)--(c);
  \foreach \p/\n/\q in {a/x/below left,b/y/below right,c/z/above}{\fill[ink] (\p) circle(1.8pt) node[\q]{$\n$};}
  \node[nt] at (0.95,-1.0) {(b) $D_r$ sent along two sides:\\ cost $2\log r$};
 \end{scope}
 \begin{scope}[xshift=10.1cm]
  \coordinate (a) at (0,0); \coordinate (b) at (1.9,0); \coordinate (c) at (0.95,1.645);
  \fill[tealblue!14] (a)--(b)--(c)--cycle;
  \draw[tealblue,line width=1.3pt] (a)--(b)--(c)--cycle;
  \foreach \p/\n/\q in {a/x/below left,b/y/below right,c/z/above}{\fill[ink] (\p) circle(1.8pt) node[\q]{$\n$};}
  \node[nt] at (0.95,-1.0) {(c) $D_r$ in large powers:\\ half the perimeter, $\frac32\log r$};
 \end{scope}
 \begin{scope}[yshift=-2.55cm]
  \draw[-{Stealth[length=2mm]},ink!70] (1.1,0)--(12,0) node[right]{$H/\log2$};
  \foreach \v/\x in {1/1.5,\tfrac32/6,2/10.5}{\draw[ink!70] (\x,0.1)--(\x,-0.1) node[below]{$\v$};}
  \draw[tealblue,line width=4pt] (4.893,0)--(6,0);
  \fill[rust] (10.5,0) circle(2.2pt); \fill[tealblue] (6,0) circle(2.2pt);
  \node[above=3pt] at (10.5,0) {$D_2$, two sides};
  \node[above=3pt,anchor=south west] at (5.85,0) {$D_2$: the price};
  \draw[ink!70] (4.893,0.1)--(4.893,-0.1) node[below]{$1.377$};
  \node[above=3pt,anchor=south east] at (5.6,0) {the tensor \eqref{eq:Wtensor}: an interval};
 \end{scope}
\end{tikzpicture}
\caption{Prices on a segment and on an equilateral triangle of side $1$. For a matrix only length and rank matter. An index with $r$ values shared by three sites costs less than two wires, because many copies can be packed together. On the scale below the value for $D_2$ is known. For the next simplest tensor we know only an interval.}\label{fig:price}
\end{figure}

\emph{Three sites.} Let now three parties at $x,y,z$ share one index with $r$ values. In tensor form this is $D_r=\sum_{i=1}^re_i\otimes e_i\otimes e_i$. Sending the index from $x$ to $y$ and from $y$ to $z$ costs $(|x-y|+|y-z|)\log r$. In large tensor powers one can do better. Three wires with $n$ values each, one along every side, can be transformed by linear maps at the three sites into $D_m$ with $m=n^{2-o(1)}$ (Strassen; see \cite[Lemma~4.3]{OAI-ATG}). The wires cost the perimeter times $\log n$, so $D_r$ costs at most half the perimeter times $\log r$; for an equilateral triangle of side $1$ this is $\frac32\log r$ instead of $2\log r$ (\cref{fig:price}(b), (c)).

Such a transformation gives an upper bound for the cost. A price, as defined below, is a number attached to the tensor which no transformation can increase, and so it is a lower bound for the cost of every way of producing the tensor from wires. For $D_r$ on three sites the two bounds agree. In general, for a finite set $S$ of sites the price of $D_r$ is $w(S)\log r$ with
\[
 w(S)=\sqrt{2\pi}\;\mathbb E\max_{x\in S}\langle g,x\rangle,\qquad g\text{ standard Gaussian},
\]
the \emph{mean width} of $S$, normalized so that a segment has its length \cite[Thm.~5.3]{OAI-EUC}, \cite{BryantTupper2014}. For other tensors we make no claim that the price is attained by a transformation.

\emph{All tensors.} The rank of a matrix is multiplicative for $\otimes$, additive for block sums, and does not increase under row and column operations. For tensors with more than two indices there are many functions with these properties, and Strassen's theory \cite{Strassen1988} studies all of them. A \emph{restriction} of $T$ is a tensor obtained by applying a linear map in each index, and a \emph{spectral point} is a function $\varphi\ge0$ on tensors with a given set of indices which is multiplicative for $\otimes$, additive for block sums, does not increase under restriction, and has the value $r$ on $D_r$.

\begin{definition}[{\cite[\S2.1]{ATC-I}}]\label{def:price}
Let the sites be points of $\ell^2(\N,\R)$. A \emph{rational Euclidean price} $H$ assigns to a nonzero tensor over $\Q$ with indices placed at the points of a finite set $S$ the number
\[
 H(T)=w(S)\,\log\varphi_S(T)
\]
with a spectral point $\varphi_S$, where $w(S)=|x-y|$ for $S=\{x,y\}$, and $H(T)=0$ if all indices are at one point. It is required to respect permutation and grouping of indices at the same site and the insertion of indices with one value, and to be homogeneous: dilating all sites by $t>0$ multiplies $H$ by~$t$. Put $H(0)=-\infty$.
\end{definition}

The widths of larger sets need not be prescribed: they are forced to be the mean widths \cite[\S2.1]{ATC-I}. The price is additive under $\otimes$. Since $T+U$ is a restriction of the block sum of $T$ and $U$, one has $\varphi_S(T+U)\le\varphi_S(T)+\varphi_S(U)$ and hence
\begin{equation}\label{eq:softmax}
 H(T+U)\le\max\{H(T),H(U)\}+w(S)\log2 .
\end{equation}
So a sum of $\ee^{o(k)}$ tensors costs, up to $o(k)$, no more than the most expensive one. Multiplying $T$ by a nonzero scalar does not change the price, which is therefore blind to the size of the entries. By \eqref{eq:twosite} prices differ only on tensors with at least three indices. The existence of a Euclidean price is a theorem \cite[Thm.~1.1]{OAI-EUC}; no formula for one is known. Even for the tensor
\begin{equation}\label{eq:Wtensor}
 e_1\otimes e_0\otimes e_0+e_0\otimes e_1\otimes e_0+e_0\otimes e_0\otimes e_1
\end{equation}
on an equilateral triangle of side $1$ we do not know the value, nor whether it depends on the price. Its asymptotic subrank is $3/2^{2/3}$ by Strassen \cite{Strassen1991} and its asymptotic rank is $2$; every spectral point lies between the two, so that $1.377\log2\le H\le1.5\log2$.

\subsection{The arithmetic condition}\label{subsec:admissible}
Nothing so far uses that the entries are rational numbers. Arithmetic enters when a tensor is replaced by a congruent one.

\begin{example}[{\cite[p.~13]{ATC-I}}]\label{ex:hidden}
Modulo $16$,
\[
 D=\begin{pmatrix}1&4\\4&16\end{pmatrix}\equiv\begin{pmatrix}1&4\\4&0\end{pmatrix}=X .
\]
$D$ has rank one and price zero. $X$ has rank two, although its entries are small: its Euclidean norm is $\sqrt{33}<8$. Reduction to small residues may raise the price (\cref{fig:congruence}).
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
 \begin{scope}[x=0.72cm,y=0.205cm]
  \fill[rust!12] (0,0)--(1,4)--(5,4)--(4,0)--cycle;
  \draw[-{Stealth[length=1.6mm]},ink!45] (-0.4,0)--(6.2,0); \draw[-{Stealth[length=1.6mm]},ink!45] (0,-1.5)--(0,18.5);
  \draw[tealblue!60,dashed] (0,0)--(4.45,17.8);
  \draw[-{Stealth[length=1.8mm]},rust,line width=1pt] (4,15.2)--(4,0.9);
  \draw[-{Stealth[length=2mm]},ink,line width=1.1pt] (0,0)--(1,4) node[above left=-1pt and 6pt]{$(1,4)$};
  \fill[tealblue] (4,16) circle(2pt) node[right=2pt,ink]{$(4,16)$, second row of $D$};
  \fill[rust] (4,0) circle(2pt) node[below=2pt,ink]{$(4,0)$, second row of $X$};
  \node[rust,right,align=left] at (4.1,9.2) {$-16$: nothing\\ changes mod $2^4$};
  \node[rust!80!black] at (2.55,1.9) {area $16$};
 \end{scope}
 \begin{scope}[shift={(8.6,0.3)},x=1.35cm,y=1cm]
  \node[anchor=west] at (0,2.75) {binary digits of agreement per copy};
  \fill[rust!30] (0,1.75) rectangle (4,2.2); \draw[rust] (0,1.75) rectangle (4,2.2);
  \node at (2,1.975) {one copy: $4$};
  \fill[tealblue!25] (0,0.85) rectangle (2.522,1.3); \draw[tealblue] (0,0.85) rectangle (2.522,1.3);
  \node at (1.26,1.075) {many copies: $\le2.52$};
  \draw[ink!60] (0,0.45)--(4.3,0.45);
  \foreach \x in {0,1,2,3,4}{\draw[ink!60] (\x,0.5)--(\x,0.4) node[below]{$\x$};}
  \draw[tealblue,densely dotted,thick] (2.522,0.45)--(2.522,0.85);
 \end{scope}
\end{tikzpicture}
\caption{A hidden rank (\cref{ex:hidden}). Left: the rows of $D$ lie on one line, so $D$ has rank one. Subtracting $16$ from one entry moves the second row off this line and raises the rank, while $D$ and $X$ stay congruent modulo $16$. The area spanned by the rows of $X$ is then divisible by $16$, and it is at most $\|X\|_2^2=33$; this is \eqref{eq:minor}. Right: for this reason the trick cannot be repeated in tensor powers at the same rate. The limit is $\log_2\|X\|_2=\log_2\sqrt{33}$.}\label{fig:congruence}
\end{figure}

For matrices the increase can be bounded. Let $X\equiv D\pmod{M}$ be integral matrices, $r=\rank X>s=\rank D$. Expanding an $r\times r$ minor of $X=D+M\cdot(\dots)$ by columns one sees that it is divisible by $M^{r-s}$. Some such minor is not zero, and by Hadamard's inequality it is at most $\|X\|_2^r$. Hence
\begin{equation}\label{eq:minor}
 (r-s)\log M\le r\log\|X\|_2 .
\end{equation}
The only arithmetic used is that a nonzero integer has absolute value at least $1$. If $M=2^a$ and $\|X\|_2<2^{a-1}$ it gives $r\le a\,s$: a short residue has at most $a$ times the rank. For tensors with three indices no determinant computes $\varphi_S$, and a statement of this kind becomes a condition on the price.

\begin{definition}[{\cite[Def.~2.1]{ATC-I}}]\label{def:admissible}
For an integral tensor $D$ let $R_aD$ be the tensor of its residues modulo $2^a$ of least absolute value. A rational Euclidean price $H$ is \emph{admissible} if for every placement of positive width $w$, with $\varphi=\exp(H/w)$,
\begin{equation}\label{eq:test}
 a\ge2,\quad0<\|R_aD\|_2<2^{a-1}\quad\Longrightarrow\quad\varphi(R_aD)\le4a\,\varphi(D).
\end{equation}
\end{definition}

In \cref{ex:hidden}, $a=4$ and $X=R_4D$. By the preceding paragraph every price passes the test at two sites, with $a$ in place of $4a$. The factor is harmless because it is linear in the number of digits: in the $k$-th tensor power, with precision $2^{ck}$, it contributes $O(\log k)$ to the price, compared with quantities of order $k$. The form of the test goes back to Rodgers \cite[Thms.~2.2 and~3.3]{Rodgers-R2}, who also showed that one prime suffices.

It is the following consequence that is used. For a number field $F$ let $n_v=[F_v:\Q_v]/[F:\Q]$, and let $\ell_v(T)$ be the logarithm of the largest absolute value of an entry of $T$ at a finite place, and of the Euclidean norm at an infinite one. The height is $h(T)=\sum_vn_v\ell_v(T)$.

\begin{theorem}[{Height bound, \cite[Thm.~2.2]{ATC-I}}]\label{thm:height}
Admissible prices exist. Every rational Euclidean price extends to tensors over $\Qbar$, and its extensions form one orbit under $\Gal(\Qbar/\Q)$. Let $H$ be an extension of an admissible price. Fix a placement, and let $T\ne0$ be a tensor over $F$, $V$ a finite set of places of $F$, and $\delta,a_v>0$ for $v\in V$. Suppose that for arbitrarily large $k$ there are tensors $D_{v,k}$ over $F$, $v\in V$, of the same format as $T^{\otimes k}$ with
\[
 H(D_{v,k})\le k\,(H(T)-\delta),\qquad \ell_v(T^{\otimes k}-D_{v,k})\le k\,(\ell_v(T)-a_v).
\]
Then $\sum_{v\in V}n_va_v\le h(T)$. Conversely, this statement for $F=\Q$ and $V=\{2\}$ implies admissibility.
\end{theorem}

In words, \emph{if a tensor can be approximated at several places by cheaper tensors, the total precision per copy is at most its height}. The saving $\delta$ may be as small as one likes, and different places may use different approximants. In \cref{ex:hidden} the matrix $X$ is approximated by a cheaper one to $4$ binary digits. But this cannot be repeated in every power: by the theorem, or already by \eqref{eq:minor} applied to powers, the precision per copy is asymptotically at most $\log_2\sqrt{33}\approx2.52$ digits.

A condition at the prime $2$ thus controls all places. The proof \cite[\S2.5]{ATC-I} combines the approximants at the finite places by the Chinese remainder theorem, goes down to $\Q$ by a trace, and changes the modulus into a power of $2$.

In \cite[Thm.~3.1]{ATC-I} the height bound is turned into prices at each place, and from these the degrees of \cref{sec:curve} are defined.

\subsection{Comparison with flats and modularity}\label{subsec:atg}
Arithmetic tensor geometry studies how cheaply integral tensors can be approximated when errors are allowed at $2$ and at infinity at the same time, and the functions on tensors which are stable under such approximation. In \cite{Eto-ITK} the basic object is a \emph{flat}: a real function $F$ on rational tensors placed in the plane $\R^2$ which is monotone under restriction, additive for $\otimes$, compatible with grouping, satisfies a sum rule like \eqref{eq:softmax}, vanishes when all indices are at one point, and charges the Euclidean distance for a wire. That it has the form $w(S)\log\varphi_S$ is then a consequence \cite[\S3]{Eto-ITK}. A flat is \emph{homogeneous} if dilating the plane by $t\ge0$ multiplies it by $t$.

The arithmetic conditions differ in form. ATG compares two tensors. For nonzero integral tensors with the same set of indices one writes $S\preceq T$ if for every $\varepsilon>0$ and every integer $c\ge1$ there is $\kappa$ such that for all sufficiently large $n$
\begin{equation}\label{eq:twoerror}
\begin{gathered}
 S^{\otimes n}=P+G+L,\qquad P=\Bigl(\bigotimes_iM_i\Bigr)\bigl(D_m\otimes T^{\otimes n}\bigr),\quad m\le2^{\varepsilon n},\\
 G\in2^{cn}\Z,\qquad|L|\le2^{-cn}\quad\text{(entrywise)},
\end{gathered}
\end{equation}
where the $M_i$, one for each index, are matrices over $\Z[1/2]$ whose entries have numerators and denominators at most $2^{\kappa n}$ \cite[Def.~5.1]{OAI-ATG}. The factor $D_m$ provides $m$ copies of $T^{\otimes n}$. Without $G$ and $L$ the relation says that so many copies of $T^{\otimes n}$ can be transformed into $S^{\otimes n}$; for matrices it gives $\rank S\le\rank T$. A flat is \emph{modular} if $S\preceq T$ implies $F(S)\le F(T)$ for nonzero integral tensors. The relation in the Lean development of Alp\"oge and coauthors \cite{ALP-LEAN}, which has a different form, gives the same notion \cite[Thm.~III]{Eto-ITK}. Admissibility, by contrast, is a quantitative statement about one congruence.

\begin{proposition}\label{prop:admmod}
Let $H$ be an admissible Euclidean price, and restrict it to tensors placed in a plane $\R^2\subset\ell^2$. With the value at zero tensors changed from $-\infty$ to $0$, this is a homogeneous modular flat in the sense of \cite{Eto-ITK}.
\end{proposition}
\begin{proof}
\emph{Flat and homogeneous} (see also \cite[\S2.1]{ATC-I}). Monotonicity and additivity for $\otimes$ are properties of $\varphi_S$. Compatibility with grouping, and with several indices at one site, is part of \cref{def:price}. The sum rule is \eqref{eq:softmax}, because the price of $D_2$ on $S$ is $w(S)\log2$. At one point the price is $0$, which also gives homogeneity for $t=0$; for $t>0$ it is assumed. A wire costs its length by \eqref{eq:twosite}.

\emph{Modular.} Let $S\preceq T$ be nonzero integral tensors with $r$ indices, and $e$ the number of entries of $S$. If the placement has width $0$, both prices are $0$. Otherwise put $\varphi=\exp(H/w)$, which is invariant under nonzero scalars. Fix $\varepsilon>0$ and an integer $c$ with $2^c\ge4\max(\|S\|_2,\sqrt e)$. For these $\varepsilon$ and $c$ take $\kappa$ and a large $n$ as in \eqref{eq:twoerror}. Since $D_m\otimes T^{\otimes n}$ has price $w\log m+nH(T)$, we have
\[
 \varphi(P)\le2^{\varepsilon n}\varphi(T)^n .
\]
As $T$ is integral, there is an integer $J\ge2$ with $J=O(n)$, for instance $J=\max(2,r\lceil\kappa n\rceil)$, such that $N=2^J$ clears the denominators of $P$. The tensor $S^{\otimes n}$ has $e^n$ entries, so $\|L\|_2\le e^{n/2}2^{-cn}\le4^{-n}$. Put $Y=P+G=S^{\otimes n}-L$. It is not zero, because $\|S^{\otimes n}\|_2\ge1$.

\emph{The error at $2$.} Let $a=J+cn$. Then $NY=NP+NG$ is integral and congruent to $NP$ modulo $2^a$, and
\[
 0<\|NY\|_2\le2^J\bigl(\|S\|_2^n+4^{-n}\bigr)\le2^J\,4^{-n}\bigl(2^{cn}+1\bigr)<2^{a-1}.
\]
Hence $NY=R_a(NP)$, and \eqref{eq:test} gives $\varphi(Y)\le4a\,\varphi(P)$.

\emph{The real error.} $NL=NS^{\otimes n}-NY$ is integral and congruent to $-NY$ modulo $2^J$, and $\|NL\|_2\le2^J4^{-n}<2^{J-1}$. If $L\ne0$, then $NL=R_J(-NY)$, and \eqref{eq:test} with $a=J$ gives $\varphi(L)\le4J\,\varphi(Y)$. If $L=0$ this is trivial.

Together, $\varphi(S)^n\le\varphi(Y)+\varphi(L)\le(1+4J)\,4(J+cn)\,2^{\varepsilon n}\,\varphi(T)^n$. Take $n$-th roots, let $n\to\infty$ and then $\varepsilon\to0$.
\end{proof}

\Cref{fig:modular} shows the two steps and the resulting inclusion.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
 \begin{scope}
  \draw[-{Stealth[length=1.6mm]},ink!45] (-0.6,-0.55)--(5.6,-0.55) node[below left,ink]{distance in $\mathbb R$};
  \draw[-{Stealth[length=1.6mm]},ink!45] (-0.6,-0.55)--(-0.6,2.75) node[above,ink,anchor=south west,xshift=-4pt]{distance at $2$};
  \draw[rust,line width=1.1pt] (0,0)--(4.1,0.12) node[midway,above,ink]{$G\in2^{cn}\mathbb Z$};
  \draw[tealblue,line width=1.1pt] (4.1,0.12)--(4.25,2.1) node[midway,left,ink]{$|L|\le2^{-cn}$};
  \fill[ink] (0,0) circle(2pt) node[above=2pt]{$P$} (4.1,0.12) circle(2pt) node[right=2pt]{$Y$} (4.25,2.1) circle(2pt) node[above=1pt]{$S^{\otimes n}$};
  \node[anchor=north west,align=left] at (-0.6,-1.05) {first test, modulo $2^{J+cn}$:\quad $\varphi(Y)\le4(J+cn)\,\varphi(P)$\\[2pt] second test, modulo $2^{J}$:\quad\ \ $\varphi(L)\le4J\,\varphi(Y)$};
 \end{scope}
 \begin{scope}[xshift=7.4cm,yshift=-0.35cm]
  \draw[ink!60,rounded corners=8pt] (0,-1.5) rectangle (7.6,3.2);
  \node[anchor=north west] at (0.2,3.1) {homogeneous flats in $\mathbb R^2$};
  \draw[tealblue,thick,rounded corners=8pt,fill=tealblue!6] (0.45,-1.2) rectangle (7.15,2.35);
  \node[anchor=north west,tealblue!80!black] at (0.65,2.25) {modular: monotone for $\preceq$};
  \draw[rust,thick,densely dashed,rounded corners=8pt,fill=rust!8] (0.9,-0.9) rectangle (4.75,1.5);
  \node[align=center] at (2.82,0.3) {restrictions of\\ admissible prices\\ on $\ell^2$};
  \node[align=center] at (5.95,0.3) {empty?\\ not known};
 \end{scope}
\end{tikzpicture}
\caption{From admissibility to modularity (\cref{prop:admmod}). Left: in \eqref{eq:twoerror} the step from $P$ to $S^{\otimes n}$ is the sum of an error that is small at $2$ and one that is small in $\mathbb R$. After multiplication by $2^J$ each step becomes a congruence with a short residue, and the test \eqref{eq:test} bounds its price. Right: the resulting inclusion. The dashed border marks the converse, for which we know neither a proof nor a counterexample.}\label{fig:modular}
\end{figure}

This is a direct variant of an argument of Nilsson \cite[\S4]{Nilsson-PR}. He works at one spectral point, assumes an asymptotic form of the estimate for short residues, and treats the two errors by the same two congruences. Here the explicit inequality \eqref{eq:test} is applied twice, and its losses are visibly polynomial in $n$. We include the proof because it shows how a test at $2$ controls an error at infinity: after clearing denominators, a small real number is a short residue.

For the converse, we know neither a proof that a modular homogeneous flat which comes from a Euclidean price satisfies \eqref{eq:test}, nor a counterexample; \cite[\S5]{Eto-ITK} records as open whether modularity implies a uniform estimate of this kind. Nor do we know whether every homogeneous flat in $\R^2$ extends to a price on $\ell^2$. \Cref{tab:atg} lists the relations between the two theories.

\begin{table}[ht]
\caption{Arithmetic tensor geometry and the input of the arithmetic tensor curve. In no row are the two definitions literally the same.}\label{tab:atg}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Notions compared & Relation & Comment\\
\midrule
Euclidean price on $\ell^2$; homogeneous flat on $\R^2$ & price $\Rightarrow$ flat & by restriction; whether flats extend to $\ell^2$ is not known\\
admissible; Rodgers' criterion at one prime & equivalent & at each placement, for a given Euclidean price \cite[Thm.~2.2]{Rodgers-R2}\\
admissible; modular & admissible $\Rightarrow$ modular & in a plane, \cref{prop:admmod}; converse not known\\
preorder \eqref{eq:twoerror}; hypothesis of \cref{thm:height} & analogy & one approximant with two errors; one approximant for each place\\
radix independence of $\preceq$ \cite{Eto-Radix}; \cref{thm:height} & analogy & both pass from $2$ to other primes, one for a relation between tensors, the other for one functional; we know no implication between them\\
\bottomrule
\end{tabularx}
\end{table}

\emph{Existence.} ATG is also used to prove that admissible prices exist. In \cite[\S2.3]{ATC-I} such a price is obtained from the product formula of \cite[Thm.~3.5]{OAI-RHE}. That result starts with a modular flat which is minimal in a suitable sense. Modular flats exist because the rank of a matrix cannot drop much under the two errors of \eqref{eq:twoerror}, together with an induction on the dimension \cite[Thms.~2.1 and~5.8]{OAI-ATG}. So ATG enters the curve twice, through the notion of a price and through the existence of an admissible one. (The word ``admissible'' has a different meaning in \cite[Def.~3.35]{OAI-RHE}.)
\section{The arithmetic tensor curve}\label{sec:curve}

Fix an admissible Euclidean price $H$ (\cref{def:admissible}). To count zeros as Weil did, one needs a space with orbits; but to count anything one needs ranks and degrees first, and these are what a price can supply. Paper~I \cite{ATC-I} therefore constructs bundles with a rank and a degree, then spaces of sections and the motions of their zero conditions, and last the positions at which sections are evaluated. The curve of $F$ is a quotient of the space of positions, \emph{together with} the sections and degrees from which it was made. Each subsection below begins with what is still missing. \Cref{tab:roles} records what each constituent is used for.

\begin{table}[ht]
\caption{The constituents of the curve, in the order of their construction. The upper half does not involve positions.}\label{tab:roles}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Constituent & What it provides & Where it is used\\
\midrule
arithmetic system (\cref{subsec:systems}) & bundles, generic fibres, rank, degree & everywhere\\
sections (\cref{subsec:sections}) & zero conditions, and the change of degree when two conditions meet at a prime & degree formula\\
marked levels (\cref{subsec:motions}) & labels in a compact group $G$; the class $h_p$ & degree formula for representations of $G$\\
group of motions $\R\times K$ (\cref{subsec:motions}) & the flow; all labels at once & coefficients; harmonic forms as a representation\\
\midrule
positions $Y$ (\cref{subsec:stack}) & a space on which sections are functions & orbits, values of harmonic forms\\
quotient $\cC_F$ (\cref{subsec:stack,subsec:orbits}) & the field $F$; places, covers, stabilizers & local factors at all places; passage from $\pi$ to $V_\pi$\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Bundles before the curve}\label{subsec:systems}

\emph{How much of a curve is needed to speak of sections and degrees?} On a smooth projective curve $D$ over a field one can study vector bundles without mentioning points. One keeps the functor which sends a coherent sheaf to its generic fibre, the rank of the generic fibre, and the degree of the sheaf. These data can be written down as axioms, and then one may look for other examples.

\begin{definition}[{Arithmetic system, abridged from \cite[\S4.1]{ATC-I}}]\label{def:system}
An \emph{arithmetic system} consists of $\Q$-linear abelian symmetric tensor categories $\mathcal A$ (coherent objects) and $\cC_\eta$ (generic objects) and an exact tensor functor $A\mapsto A_\eta$ between them, the \emph{generic fibre}. Generic objects have an additive rank in $\R_{\ge0}$, positive on nonzero objects and multiplicative under $\otimes$; write $|A|$ for the rank of $A_\eta$. Objects of $\mathcal A$ have an additive degree $d(A)\in\R$, and every nonzero object of rank zero has positive degree. A \emph{bundle} is an object without nonzero subobjects of rank zero. Tensoring with a bundle is exact, every object is a quotient of a bundle, and $d(A\otimes B)=|A|\,d(B)+d(A)\,|B|$ for bundles $A,B$.
\end{definition}

These are the properties we need, not a characterization; the systems used in the source have further ones (they are ``full'' and ``trimmed''). For $\mathcal A=\mathrm{Coh}(D)$ one recovers vector bundles on $D$ with their rank and degree. In general ranks are real numbers, because the objects are limits of arrays whose dimensions are rescaled.

A finite place $v$ of $F$ enters through a family of lines $\mathbf 1_v[s]$, $s\in\R$, with trivial generic fibre and
\[
 d(\mathbf 1_v[s])=n_v\,s ,\qquad n_v=[F_v:\Q_v]/[F:\Q],
\]
where $s$ is measured in the values of $-\log|\cdot|_v$, for the absolute value extending the $p$-adic one of $\Q$. They correspond to the line bundles attached to multiples of a point, but $s$ need not lie in the value group of $F_v$. The quotients $\mathbf 1_v[u]/\mathbf 1_v[l]$ have rank zero and carry the local information at $v$. So places are present from the beginning, as torsion objects and not yet as points of a space.

\emph{How the price enters.} Let $S,T$ be matrices and $A,B,g$ linear maps with $B(S\otimes1_X)A=T\otimes g$. Comparing ranks gives $\rank T\cdot\rank g\le\rank S\cdot\dim X$. Now let $S=(S_i)$ and $T=(T_i)\neq0$ be families of rational matrices with the same index set for $i$, that is, tensors. Place the row and the column index at distance one and the index $i$ at other sites. The existence theorem \cite[Thm.~4.1]{ATC-I} provides an arithmetic system in which
\begin{equation}\label{eq:rankineq}
 B(S_i\otimes1_X)A=T_i\otimes g\ \text{ for all }i\quad\Longrightarrow\quad \ee^{H(T)}\,|\operatorname{im}g|\ \le\ \ee^{H(S)}\,|X|
\end{equation}
for maps $A\colon Y^{\oplus b}\to X^{\oplus n}$, $B\colon X^{\oplus m}\to Z^{\oplus a}$ and $g\colon Y\to Z$ of generic objects. (For indices $i$ at places the source uses an extension of $H$ to more general sites, \cite[Thm.~3.1]{ATC-I}.) This is the link between the tensor price and the rank of generic objects. The height bound of \cref{thm:height} is used in the proof, to give one object prescribed reductions at many places simultaneously.

\subsection{Sections, and the measurement at a prime}\label{subsec:sections}

\emph{An abstract bundle has a rank and a degree, but it does not yet know about primes.} For this one needs conditions that can be placed somewhere, and a reason why their places matter. The system contains, for each real $w\ge0$, a bundle $T(w)$ of rank $w$ and degree zero, all of whose subobjects have degree at most zero \cite[\S\S4.5, 8.1]{ATC-I}. It serves as a space of sections. There is a family of evaluation maps on $T(w)$ indexed by a real coordinate $x$, and one can impose vanishing to real order $b\geq0$ for $x$ in an interval $I$; the target of this condition has rank $b|I|$. We call a kernel of such conditions in $T(w)$, or in a tensor product of several $T(w_i)$ with independent coordinates $x_1,\dots,x_n$, an \emph{arithmetic section space}. In general it is only a subobject of the generic fibre, and has a rank. If it is the generic fibre of a subobject of the bundle, its degree is that of the largest such subobject; otherwise one puts $d=-\infty$ \cite[\S8.1]{ATC-I}.

At a prime $p$ the evaluations at $x$ and at $x+\log p$ differ by the Frobenius of a $p$-adic ring of Fontaine \cite[\S4.4]{ATC-I}; away from $p$ they are unrelated. In this way the prime $p$ acquires a length, $\log p$.

Let $P\ge0$ be a bounded Borel function with bounded support, the \emph{order profile}, and let $K_w(P)\subset T(w)$ be the kernel of the conditions ``vanish to order $P(x)$ at $x$''. Put
\[
 \mu=\int P(x)\,\dd x,\qquad \nu=\int \ee^xP(x)\,\dd x .
\]
Then $|K_w(P)|=\max(w-\mu,0)$ \cite[Prop.~8.6]{ATC-I}: the rank is what it would be for independent conditions, wherever they are placed. The degree depends on the placement. The following elementary model shows why; \cref{fig:coincidence} illustrates it.

\begin{example}[Rank and degree at a coincidence]\label{ex:coincidence}
Let $a,b\ge1$, $N\ge a+b$, and let $m\ne0$ be an integer. The polynomials in $M=\Z[X]_{\deg<N}$ which vanish to order $a$ at $0$ and to order $b$ at $m$ form the kernel $K$ of
\[
 M\longrightarrow Q=\Z[X]/(X^a)\ \oplus\ \Z[X]/\bigl((X-m)^b\bigr).
\]
Its rank is $N-a-b$ for every $m$. Give $M\otimes\R$ the Euclidean metric of the coefficients and $Q\otimes\R$ the quotient metric, and let the degree of a lattice be minus the logarithm of its covolume; it is additive in exact sequences with induced metrics. The image of $M$ has index $|\operatorname{Res}(X^a,(X-m)^b)|=|m|^{ab}$ in $Q$. A sublattice of index $i$ has degree smaller by $\log i$, and therefore
\begin{equation}\label{eq:resultant}
 \deg K=\deg M-\deg Q+ab\,\log|m| .
\end{equation}
If $M\to Q$ were onto, the last term would be absent. For $m=p$ it is $ab\log p$: the points $0$ and $p$ are different but coincide modulo $p$, so the two conditions are independent over $\Q$ and not over $\Z$, and the kernel has degree larger by $ab\log p$ than for independent conditions with the same $\deg Q$. (The metric on $Q$ depends on $m$ as well; that is a contribution of the infinite place.) The simplest case of the phenomenon is given in \cite[\S1.1]{ATC-I}: the vectors $(1,0)$ and $(1,p)$ span a sublattice of index $p$ in $\Z^2$.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
 \begin{scope}
  \node[anchor=west,font=\footnotesize\bfseries] at (-0.5,3.5) {(a) over $\mathbb Q$};
  \draw[ink!60] (-0.5,1.9)--(4.3,1.9);
  \foreach \i in {0,1,2,3,4}{\draw[ink!60] (\i*0.95,1.97)--(\i*0.95,1.83);}
  \fill[tealblue] (0,1.9) circle(2.6pt) node[below=3pt,ink]{$0$} node[above=3pt,ink]{order $a$};
  \fill[rust] (2.85,1.9) circle(2.6pt) node[below=3pt,ink]{$p=3$} node[above=3pt,ink]{order $b$};
  \node[anchor=west,font=\footnotesize\bfseries] at (-0.5,0.95) {(b) modulo $p$};
  \begin{scope}[shift={(2.7,-0.35)}]
   \draw[ink!60] (0,0) circle(0.72);
   \foreach \a in {90,210,330}{\draw[ink!60] (\a:0.65)--(\a:0.79);}
   \fill[tealblue] (90:0.72) circle(3.4pt); \fill[rust] (90:0.72) circle(1.6pt);
   \node[above=3pt] at (90:0.72) {$0=p$}; \node at (210:1.0) {$2$}; \node at (330:1.0) {$1$};
  \end{scope}
 \end{scope}
 \begin{scope}[shift={(7.0,-0.1)},x=0.5cm,y=0.5cm]
  \node[anchor=west,font=\footnotesize\bfseries] at (-3.2,7.2) {(c) $a=b=1$: the values $(f(0),f(3))$};
  \fill[tealblue!16] (0,0)--(1,1)--(1,4)--(0,3)--cycle;
  \fill[rust!30] (-3,-2) rectangle (-2,-1);
  \draw[-{Stealth[length=1.5mm]},ink!45] (-3.4,0)--(5.1,0) node[right,ink]{$f(0)$};
  \draw[-{Stealth[length=1.5mm]},ink!45] (0,-2.5)--(0,5.2) node[above,ink]{$f(3)$};
  \draw[ink!50] (-3,-2) circle(1.3pt);
  \draw[ink!50] (-3,-1) circle(1.3pt);
  \fill[tealblue] (-3,0) circle(2.3pt);
  \draw[ink!50] (-3,1) circle(1.3pt);
  \draw[ink!50] (-3,2) circle(1.3pt);
  \fill[tealblue] (-3,3) circle(2.3pt);
  \draw[ink!50] (-3,4) circle(1.3pt);
  \fill[tealblue] (-2,-2) circle(2.3pt);
  \draw[ink!50] (-2,-1) circle(1.3pt);
  \draw[ink!50] (-2,0) circle(1.3pt);
  \fill[tealblue] (-2,1) circle(2.3pt);
  \draw[ink!50] (-2,2) circle(1.3pt);
  \draw[ink!50] (-2,3) circle(1.3pt);
  \fill[tealblue] (-2,4) circle(2.3pt);
  \draw[ink!50] (-1,-2) circle(1.3pt);
  \fill[tealblue] (-1,-1) circle(2.3pt);
  \draw[ink!50] (-1,0) circle(1.3pt);
  \draw[ink!50] (-1,1) circle(1.3pt);
  \fill[tealblue] (-1,2) circle(2.3pt);
  \draw[ink!50] (-1,3) circle(1.3pt);
  \draw[ink!50] (-1,4) circle(1.3pt);
  \draw[ink!50] (0,-2) circle(1.3pt);
  \draw[ink!50] (0,-1) circle(1.3pt);
  \fill[tealblue] (0,0) circle(2.3pt);
  \draw[ink!50] (0,1) circle(1.3pt);
  \draw[ink!50] (0,2) circle(1.3pt);
  \fill[tealblue] (0,3) circle(2.3pt);
  \draw[ink!50] (0,4) circle(1.3pt);
  \fill[tealblue] (1,-2) circle(2.3pt);
  \draw[ink!50] (1,-1) circle(1.3pt);
  \draw[ink!50] (1,0) circle(1.3pt);
  \fill[tealblue] (1,1) circle(2.3pt);
  \draw[ink!50] (1,2) circle(1.3pt);
  \draw[ink!50] (1,3) circle(1.3pt);
  \fill[tealblue] (1,4) circle(2.3pt);
  \draw[ink!50] (2,-2) circle(1.3pt);
  \fill[tealblue] (2,-1) circle(2.3pt);
  \draw[ink!50] (2,0) circle(1.3pt);
  \draw[ink!50] (2,1) circle(1.3pt);
  \fill[tealblue] (2,2) circle(2.3pt);
  \draw[ink!50] (2,3) circle(1.3pt);
  \draw[ink!50] (2,4) circle(1.3pt);
  \draw[ink!50] (3,-2) circle(1.3pt);
  \draw[ink!50] (3,-1) circle(1.3pt);
  \fill[tealblue] (3,0) circle(2.3pt);
  \draw[ink!50] (3,1) circle(1.3pt);
  \draw[ink!50] (3,2) circle(1.3pt);
  \fill[tealblue] (3,3) circle(2.3pt);
  \draw[ink!50] (3,4) circle(1.3pt);
  \fill[tealblue] (4,-2) circle(2.3pt);
  \draw[ink!50] (4,-1) circle(1.3pt);
  \draw[ink!50] (4,0) circle(1.3pt);
  \fill[tealblue] (4,1) circle(2.3pt);
  \draw[ink!50] (4,2) circle(1.3pt);
  \draw[ink!50] (4,3) circle(1.3pt);
  \fill[tealblue] (4,4) circle(2.3pt);
  \draw[tealblue,thick] (0,0)--(1,1)--(1,4)--(0,3)--cycle;
  \node[anchor=west,align=left] at (5.3,3.2) {filled: values of\\ integer polynomials,\\ $f(0)\equiv f(3)$ mod $3$};
  \node[anchor=west,align=left] at (5.3,-1.3) {square cell: area $1$\\ slanted cell: area $3$};
 \end{scope}
 \begin{scope}[shift={(-0.5,-3.9)}]
  \node[anchor=west,font=\footnotesize\bfseries] at (0,2.0) {(d) on the curve};
  \draw[-{Stealth[length=2mm]},ink!70] (0,0)--(15,0) node[below left=2pt]{$x$};
  \fill[tealblue!25] (2.2,0) rectangle (3.5,0.9); \draw[tealblue] (2.2,0) rectangle (3.5,0.9);
  \fill[rust!22] (8.2,0) rectangle (9.5,1.3); \draw[rust] (8.2,0) rectangle (9.5,1.3);
  \node at (2.85,0.45) {order $a$}; \node at (8.85,0.65) {order $b$};
  \node[below] at (2.85,0) {$I$}; \node[below] at (8.85,0) {$I+\log p$};
  \draw[-{Stealth[length=2mm]},ink!80] (3.65,0.55) to[bend left=14] node[above]{Frobenius at $p$, time $\log p$} (8.05,0.75);
  \node[anchor=west,align=left] at (10.2,0.85) {rank lost: $(a+b)\,|I|$\\[2pt] overlap at $p$: $ab\,(\log p)\int_I\ee^x\,\dd x$};
 \end{scope}
\end{tikzpicture}
\caption{How a degree notices a prime (\cref{ex:coincidence}). (a) Vanishing at $0$ and at $p$ are independent conditions over $\mathbb Q$, and the rank counts them separately. (b) Modulo $p$ the two points coincide. (c) Hence the values of an integer polynomial at $0$ and $p$ fill only a sublattice of index $p$; for orders $a,b$ the index is $p^{ab}$. This index is the term $ab\log p$ in \eqref{eq:resultant}. (d) On the arithmetic tensor curve two sets of conditions meet at $p$ when they are separated by the time $\log p$. The length \eqref{eq:overlap} of the overlap is again proportional to $ab\log p$.}\label{fig:coincidence}
\end{figure}

In the arithmetic system the positions $x$ and $x+\log p$ take the place of $0$ and $p$. Impose order $a$ on an interval $I$ and order $b$ on $I+\log p$, where $I$ is so short that $\log p$ is the only return time connecting the two sets. If $w\ge(a+b)|I|$, the ranks of the two conditions add. At the place $p$ they overlap. For any sufficiently large fixed duration, and for $w$ sufficiently large depending on that duration, the overlap has length
\begin{equation}\label{eq:overlap}
 ab\,(\log p)\int_I\ee^x\,\dd x .
\end{equation}
The factor $\ee^x$ comes from a scaling rule: translation by time $x$ preserves ranks and multiplies degrees by $\ee^x$ \cite[Props.~9.4 and~9.9]{ATC-I}. Formula \eqref{eq:overlap} is a case of \cite[Prop.~10.7]{ATC-I}; the duration is that of the interval over which lengths at $p$ are measured. The degree of the kernel exceeds the value for conditions that do not meet by at least this amount; this is how the prime enters the inequality \eqref{eq:mixed} below. The infinite place contributes a further term, with a smooth density instead of atoms at the times $j\log p$.

\subsection{Marked levels and the group of motions}\label{subsec:motions}

\emph{With the coordinate $x$ alone all primes look alike, apart from their length.} One can then only expect to see $\zeta$. An $L$-function of higher degree attaches a matrix to each prime, and the sections must be able to feel it. So the conditions are refined: besides the position $x$, a condition carries a label $g$ in a compact Lie group $G$, and the order profile becomes a function $P(x,g)$. Crossing from $x$ to $x+\log p$ multiplies the label by an element $h_p\in G$, whose conjugacy class does not depend on choices. A system of labels for which conditions of all sizes in $G$ are available, and which omits only finitely many primes, is called a \emph{marked level}; the precise requirements are in \cite[Def.~8.1]{ATC-I}. Two sources of marked levels are essential \cite[Thm.~8.8]{ATC-I}:
\begin{itemize}
\item for a finite Galois extension $L/\Q$, the group $G=\Gal(L/\Q)$, with $h_p$ the arithmetic Frobenius at unramified $p$;
\item for an elliptic curve $E/\Q$ without complex multiplication, the group $G=\SU(2)$, with $h_p$ of trace $(p+1-\#E(\F_p))/\sqrt p$ at good~$p$. (With complex multiplication, $G$ is the normalizer of a maximal torus.)
\end{itemize}
The two-dimensional representation of $\SU(2)$ in the second case belongs to the cusp form of $E$ and has infinite image, so finite groups would not suffice. The groups $\R\times G$ of the marked levels form an inverse system, with the same time $\R$ throughout. Its limit is a group
\[
 Z=\R\times K ,
\]
where $K$ is compact and surjects continuously onto $\Gal(\Qbar/\Q)$ \cite[Thm.~17.5]{ATC-I}. The factor $\R$ is time. For a number field $F\subset\Qbar$ let $K_F\subset K$ be the preimage of $\Gal(\Qbar/F)$ and $Z_F=\R\times K_F$. There is a surjection of $Z_F$ onto the global Weil group $W_F$, whose one-dimensional representations are the Hecke characters, with compact kernel \cite[Thms.~1.2 and~23.1]{ATC-I}.

\begin{definition}[Coefficient]\label{def:coefficient}
A (unitary) \emph{coefficient} on $\cC_F$ is a finite-dimensional continuous unitary representation $V$ of $Z_F=\R\times K_F$.
\end{definition}

The definition needs only the group. What the group does not give are the places of $F$: where in $Z_F$ are the Frobenius elements, and what are the local factors of $V$ at ramified places? For this the series constructs a space on which $Z$ acts and studies its orbits and stabilizers.

\subsection{Positions and the quotient}\label{subsec:stack}

\emph{Where do the sections live?} So far there are spaces of sections, but no space on which they are sections. A position should be something at which all sections can be evaluated, and two positions should be equal when sections do not separate them. The construction turns this into a definition \cite[\S\S21.3--21.7]{ATC-I}.

Sections with prescribed zeros give functions of two motions which vanish when these are close. The construction organizes such functions of $m$ motions into commutative rings $A_m$, $m\ge1$. The ring $A_2$ need not be $A_1\otimes A_1$, so the square of the curve is not a product over a base. A \emph{position} is, roughly, a point at which these functions can be evaluated, jointly with any finite number of other positions, and two positions are identified if the functions do not separate them \cite[Def.~21.10, Prop.~21.15]{ATC-I}. Positions may depend on parameters in an affine scheme; the scheme together with such a family of positions is called a \emph{test}. Positions form a presheaf $Y$ on the category of tests, on which $Z$ acts.

\begin{definition}[{\cite[\S\S1.2, 21.7]{ATC-I}}]\label{def:curve}
The \emph{arithmetic tensor curve} of $F$ is the quotient stack
\[
 \cC_F=[K_F\backslash Y]
\]
in the presheaf topos on tests, with the flow induced by translation by $\R$, together with the sections and degrees of the arithmetic system from which $Y$ was constructed.
\end{definition}

Over a test, the objects of $\cC_F$ are, up to descent, positions $y$, and the arrows $y\to y'$ are the $k\in K_F$ with $ky=y'$. The last clause of the definition is needed: the authors ``do not assert that the quotient alone determines these degrees, or that it is an algebraic stack'' \cite[p.~342]{ATC-I}. The word ``curve'' rests on an analogy of properties. There are bundles with rank and degree, finite covers indexed by field extensions, one closed orbit for each finite place, and harmonic forms in degrees $0,1,2$ (\cref{subsec:hilbert}). There are also powers $\cC_F^n$ on which the coordinates move independently, which $\Spec\Z$ does not have (\cref{subsec:whycurve}).

A coefficient $V$ now becomes a local system: the constant sheaf $V$ on $Y$ descends along $K_F$ to $\cC_F$, and the $\R$-action lifts the flow to it (see \cite[Prop.~21.20]{ATC-I}).

\subsection{Orbits, covers and local groups}\label{subsec:orbits}

\begin{theorem}[{combined from \cite[Thms.~1.2, 21.1 and~21.16, Cor.~21.18]{ATC-I}}]\label{thm:curve}
For every admissible rational Euclidean price there is an arithmetic tensor curve with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For each finite place $v$ of $F$ there is a marked family of positions over $v$. On their isomorphism classes the first positive return time of the flow is $\log q_v$. On the marked family over an infinite place the flow does not change the isomorphism class.
\item For $E\supseteq F$ the map $\cC_E\to\cC_F$ is a finite covering of degree $[E:F]$, and for $E,L\supseteq F$ the maps $\cC_E\to\cC_L$ over $\cC_F$ correspond, up to isomorphism, to $F$-embeddings $L\to E$.
\item Let $v\mid p$ have ramification index $e_v$ and residue degree $f_v$. Over a marked position above $p$, the sheets of $\cC_F\to\cC_\Q$ belonging to $v$ form $f_v$ inertia orbits of $e_v$ sheets each. Time $\log p$ permutes these orbits cyclically, as arithmetic Frobenius.
\end{enumerate}
\end{theorem}

In this sense $v$ is a closed orbit of length $\log q_v$. The position comes back only up to isomorphism, and the isomorphism is the interesting part. After time $\log q_v$ a marked position $\xi$ over $v$ comes back to $h_v^{-1}\xi$ for some $h_v\in K_F$, and the element
\[
 z_v=(\log q_v,h_v)\in Z_F
\]
fixes $\xi$. It is called a \emph{first return} at $v$ and plays the part of the Frobenius element.

\begin{example}[$F=\Q$, and a quadratic cover]\label{ex:orbits}
On $\cC_\Q$ there is one marked orbit of period $\log p$ for each prime $p$, and a fixed point for the real place. Consider $F=\Q(\sqrt{-1})$. The map $\cC_F\to\cC_\Q$ has two sheets everywhere. At $p\equiv1\pmod4$ they lie on two closed orbits of period $\log p$, for the two primes of norm $p$. At $p\equiv3\pmod 4$, time $\log p$ exchanges the sheets; there is one orbit of period $2\log p=\log p^2$. At $p=2$ there is one orbit of period $\log2$, and the two sheets are interchanged by elements of the stabilizer of the position. The covering is locally constant even there, and ramification is recorded by the stabilizer. The same happens at the infinite place. \Cref{fig:orbits} shows the four cases.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
 \node[anchor=east] at (-1.1,1.55) {$\mathcal C_F$};
 \node[anchor=east] at (-1.1,0) {$\mathcal C_{\mathbb Q}$};
 \draw[cons] (-1.4,1.2)--(-1.4,0.35);
 \begin{scope}[xshift=0.4cm]
  \draw[ink!35,densely dotted] (0.85,0)--(0.85,1.95);
  \draw[flow] (0,0) ellipse (0.85 and 0.22); \draw[flow] (0,1.25) ellipse (0.85 and 0.22); \draw[flow] (0,1.95) ellipse (0.85 and 0.22);
  \foreach \y in {0,1.25,1.95}{\fill[ink] (0.85,\y) circle(1.8pt);}
  \node at (0,2.75) {$p=5$, split};
  \node[nt] at (0,-1.1) {two orbits,\\ $\log5$ each}; \node[nt] at (0,-2.2) {sheets fixed};
 \end{scope}
 \begin{scope}[xshift=4.2cm]
  \draw[ink!35,densely dotted] (0.85,0)--(0.85,1.95);
  \draw[flow] (0,0) ellipse (0.85 and 0.22);
  \draw[tealblue,semithick] plot coordinates {(0.850,1.950) (0.845,1.973) (0.831,1.994) (0.808,2.014) (0.777,2.032) (0.736,2.048) (0.688,2.062) (0.632,2.074) (0.569,2.083) (0.500,2.090) (0.425,2.094) (0.346,2.095) (0.263,2.092) (0.177,2.087) (0.089,2.079) (0.000,2.067) (-0.089,2.053) (-0.177,2.035) (-0.263,2.015) (-0.346,1.992) (-0.425,1.966) (-0.500,1.937) (-0.569,1.906) (-0.632,1.873) (-0.688,1.837) (-0.736,1.801) (-0.777,1.762) (-0.808,1.723) (-0.831,1.682) (-0.845,1.641) (-0.850,1.600) (-0.845,1.559) (-0.831,1.518) (-0.808,1.477) (-0.777,1.438) (-0.736,1.399) (-0.688,1.363) (-0.632,1.327) (-0.569,1.294) (-0.500,1.263) (-0.425,1.234) (-0.346,1.208) (-0.263,1.185) (-0.177,1.165) (-0.089,1.147) (-0.000,1.133) (0.089,1.121) (0.177,1.113) (0.263,1.108) (0.346,1.105) (0.425,1.106) (0.500,1.110) (0.569,1.117) (0.632,1.126) (0.688,1.138) (0.736,1.152) (0.777,1.168) (0.808,1.186) (0.831,1.206) (0.845,1.227) (0.850,1.250) (0.845,1.273) (0.831,1.298) (0.808,1.322) (0.777,1.347) (0.736,1.372) (0.688,1.396) (0.632,1.420) (0.569,1.444) (0.500,1.466) (0.425,1.487) (0.346,1.507) (0.263,1.526) (0.177,1.543) (0.089,1.559) (0.000,1.573) (-0.089,1.585) (-0.177,1.595) (-0.263,1.604) (-0.346,1.610) (-0.425,1.616) (-0.500,1.619) (-0.569,1.621) (-0.632,1.622) (-0.688,1.621) (-0.736,1.619) (-0.777,1.617) (-0.808,1.613) (-0.831,1.609) (-0.845,1.605) (-0.850,1.600) (-0.845,1.595) (-0.831,1.591) (-0.808,1.587) (-0.777,1.583) (-0.736,1.581) (-0.688,1.579) (-0.632,1.578) (-0.569,1.579) (-0.500,1.581) (-0.425,1.584) (-0.346,1.590) (-0.263,1.596) (-0.177,1.605) (-0.089,1.615) (-0.000,1.627) (0.089,1.641) (0.177,1.657) (0.263,1.674) (0.346,1.693) (0.425,1.713) (0.500,1.734) (0.569,1.756) (0.632,1.780) (0.688,1.804) (0.736,1.828) (0.777,1.853) (0.808,1.878) (0.831,1.902) (0.845,1.927)} -- cycle;
  \draw[-{Stealth[length=1.8mm]},tealblue,semithick] (-0.263,2.015)--(-0.346,1.992);
  \draw[-{Stealth[length=1.8mm]},tealblue,semithick] (-0.263,1.604)--(-0.346,1.610);
  \foreach \y in {0,1.25,1.95}{\fill[ink] (0.85,\y) circle(1.8pt);}
  \node at (0,2.75) {$p=3$, inert};
  \node[nt] at (0,-1.1) {one orbit,\\ $2\log3=\log9$}; \node[nt] at (0,-2.2) {sheets fixed};
 \end{scope}
 \begin{scope}[xshift=8.0cm]
  \draw[ink!35,densely dotted] (0.85,0)--(0.85,1.6);
  \draw[flow] (0,0) ellipse (0.85 and 0.22);
  \draw[tealblue,semithick] (0,1.6) ellipse (0.89 and 0.26); \draw[flow] (0,1.6) ellipse (0.81 and 0.18);
  \fill[ink] (0.85,0) circle(1.8pt); \fill[ink] (0.81,1.6) circle(1.5pt) (0.91,1.6) circle(1.5pt);
  \draw[{Stealth[length=1.3mm]}-{Stealth[length=1.3mm]},rust] (1.02,1.38) to[bend right=70] (1.02,1.82);
  \node at (0,2.75) {$p=2$, ramified};
  \node[nt] at (0,-1.1) {one orbit,\\ $\log2$}; \node[nt] at (0,-2.2) {sheets exchanged};
 \end{scope}
 \begin{scope}[xshift=11.5cm]
  \draw[ink!35,densely dotted] (0,0)--(0,1.6);
  \fill[ink] (0,0) circle(1.8pt) (-0.05,1.6) circle(1.5pt) (0.05,1.6) circle(1.5pt);
  \draw[{Stealth[length=1.3mm]}-{Stealth[length=1.3mm]},rust] (0.18,1.38) to[bend right=70] (0.18,1.82);
  \node at (0,2.75) {$\infty$, complex};
  \node[nt] at (0,-1.1) {fixed by\\ the flow}; \node[nt] at (0,-2.2) {sheets exchanged};
 \end{scope}
 \node[anchor=east] at (-0.9,-1.1) {time}; \node[anchor=east] at (-0.9,-2.2) {stabilizer};
\end{tikzpicture}
\caption{Arithmetic of $F=\mathbb Q(\sqrt{-1})$ read from orbits (\cref{ex:orbits}). Below, a position of $\mathcal C_{\mathbb Q}$ and its orbit; above, the two sheets of $\mathcal C_F$ over it. Splitting and inertness are visible in the flow, ramification in the action of the time-zero stabilizer on the sheets (last line). The loops record periods and sheets only; the curve is a quotient stack and not a surface or a union of circles.}\label{fig:orbits}
\end{figure}

For the local factors at ramified places one needs the full stabilizer of a position. By \cite[Thm.~1.1]{ATC-III}, for every admissible price the markings can be chosen so that the stabilizer in $Z_F$ of a marked position over $v$ is, for all $F$ and $v$ simultaneously,
\[
 L_v=\begin{cases}W_{F_v}\times\SU(2)&v\text{ finite},\\ W_{F_v}&v\text{ infinite},\end{cases}
\]
with $W_{F_v}$ the local Weil group. These are the groups whose representations parametrize the representations of $\GL_n(F_v)$ in the local Langlands correspondence. The factor $\SU(2)$ accounts for monodromy, as at the primes of multiplicative reduction of an elliptic curve. Restrict a coefficient $V$ to $L_v$ and decompose $V|_{L_v}=\bigoplus_kE_k\otimes\Sym^k\C^2$. This gives an Euler factor
\begin{equation}\label{eq:euler}
 L_v(V,s)=\prod_k\det\bigl(1-q_v^{-s-k/2}\,\Phi_v\mid E_k^{I_v}\bigr)^{-1},
\end{equation}
where $\Phi_v$ lifts arithmetic Frobenius \cite[(2.6)]{ATC-IV}. At a place where inertia and $\SU(2)$ act trivially it is $\det(1-q_v^{-s}V(z_v))^{-1}$. At infinite places $V|_{W_{F_v}}$ gives gamma factors. Together with a conductor $Q(V)$ these define a completed function $\Lambda(V,s)$ \cite[(1.1)]{ATC-IV}. Coefficients thus correspond to lisse $\ell$-adic sheaves on a curve over $\F_q$, except that $V$ restricts to \emph{every} stabilizer, so that there are no places at which it is undefined. At this stage $\Lambda(V,s)$ is only a definition, by an Euler product that converges for $\Re s>1$.

\subsection{What needs the space?}\label{subsec:blackbox}
The degree formula of \cref{sec:zeros}, which gives the location and integrality of the zeros of the Euler products of marked levels, uses the arithmetic system, its sections, the marked level and the flow, but no positions. The construction of the Hilbert space of harmonic forms also uses only bundles and degrees; positions are needed to regard its elements as forms on the curve. In the argument as it is written, the quotient becomes indispensable in two places: for the completed function $\Lambda(V,s)$, whose factors at ramified and infinite places are read from stabilizers, and for the construction of $V_\pi$, where lattices are modified along moving positions.

Of the construction we use the following as black boxes: the existence of the arithmetic system \cite[Thm.~4.1]{ATC-I}, which relies heavily on the system built in \cite{OAI-RHE}; the existence of the marked levels \cite[Thm.~8.8]{ATC-I}; the group of motions \cite[Thms.~17.5 and~23.1]{ATC-I}; the identification of positions \cite[Prop.~21.15]{ATC-I}; and the determination of the stabilizers \cite[Thm.~1.1]{ATC-III}. They depend on the admissible price, its extension to $\Qbar$, and auxiliary choices of the system and the markings.
\section{From geometry to zeros of \texorpdfstring{$L$}{L}-functions}\label{sec:zeros}

Let $V$ be a coefficient on $\cC_F$ (\cref{def:coefficient}). The argument has three parts. Degrees of section spaces give numbers $t\in\R$ with integral multiplicities, and these are shown to be the ordinates of the zeros of Euler products. Harmonic forms then realize the multiplicities as dimensions, which gives
\begin{quote}
\emph{order of $\Lambda(V,\cdot)$ at $s$ \ $=$\ signed multiplicity of the exponent $s$ on harmonic forms},
\end{quote}
with all exponents in degree one on the line $\Re s=\frac12$. Finally one constructs, for each $\pi$, a coefficient $V_\pi$ with $\Lambda(V_\pi,\cdot)=\Lambda_\pi$. The first part is about growth and the second about dimensions (\cref{fig:location}). \Cref{fig:logic}, in \cref{subsec:selfadjoint}, shows the dependencies.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
 \begin{scope}
  \node[anchor=west,font=\footnotesize\bfseries] at (0,2.45) {(a) location: growth in time};
  \fill[tealblue!14] (0,-0.62) rectangle (6.6,0.62);
  \draw[rust!75,line width=.35pt] plot coordinates {(0.000,0.934) (0.009,0.903) (0.017,0.810) (0.026,0.668) (0.035,0.489) (0.043,0.292) (0.052,0.094) (0.061,-0.089) (0.069,-0.245) (0.078,-0.367) (0.087,-0.454) (0.096,-0.507) (0.104,-0.533) (0.113,-0.538) (0.122,-0.528) (0.130,-0.509) (0.139,-0.484) (0.148,-0.453) (0.156,-0.414) (0.165,-0.365) (0.174,-0.304) (0.182,-0.231) (0.191,-0.145) (0.200,-0.051) (0.208,0.046) (0.217,0.142) (0.226,0.228) (0.234,0.300) (0.243,0.353) (0.252,0.386) (0.261,0.398) (0.269,0.392) (0.278,0.371) (0.287,0.338) (0.295,0.296) (0.304,0.250) (0.313,0.199) (0.321,0.146) (0.330,0.092) (0.339,0.036) (0.347,-0.019) (0.356,-0.071) (0.365,-0.118) (0.373,-0.157) (0.382,-0.185) (0.391,-0.200) (0.399,-0.202) (0.408,-0.190) (0.417,-0.168) (0.426,-0.139) (0.434,-0.108) (0.443,-0.080) (0.452,-0.057) (0.460,-0.042) (0.469,-0.035) (0.478,-0.035) (0.486,-0.038) (0.495,-0.042) (0.504,-0.041) (0.512,-0.035) (0.521,-0.022) (0.530,-0.003) (0.538,0.020) (0.547,0.043) (0.556,0.061) (0.564,0.071) (0.573,0.071) (0.582,0.059) (0.591,0.036) (0.599,0.007) (0.608,-0.026) (0.617,-0.056) (0.625,-0.079) (0.634,-0.090) (0.643,-0.087) (0.651,-0.069) (0.660,-0.037) (0.669,0.007) (0.677,0.058) (0.686,0.112) (0.695,0.163) (0.703,0.209) (0.712,0.243) (0.721,0.264) (0.729,0.269) (0.738,0.258) (0.747,0.229) (0.756,0.186) (0.764,0.129) (0.773,0.062) (0.782,-0.010) (0.790,-0.084) (0.799,-0.153) (0.808,-0.215) (0.816,-0.265) (0.825,-0.299) (0.834,-0.318) (0.842,-0.321) (0.851,-0.310) (0.860,-0.288) (0.868,-0.259) (0.877,-0.225) (0.886,-0.190) (0.894,-0.156) (0.903,-0.121) (0.912,-0.087) (0.921,-0.051) (0.929,-0.011) (0.938,0.033) (0.947,0.082) (0.955,0.135) (0.964,0.189) (0.973,0.241) (0.981,0.287) (0.990,0.323) (0.999,0.348) (1.007,0.358) (1.016,0.356) (1.025,0.343) (1.033,0.322) (1.042,0.296) (1.051,0.266) (1.059,0.234) (1.068,0.198) (1.077,0.155) (1.086,0.103) (1.094,0.037) (1.103,-0.045) (1.112,-0.143) (1.120,-0.255) (1.129,-0.374) (1.138,-0.490) (1.146,-0.594) (1.155,-0.672) (1.164,-0.715) (1.172,-0.716) (1.181,-0.671) (1.190,-0.582) (1.198,-0.455) (1.207,-0.301) (1.216,-0.133) (1.224,0.037) (1.233,0.195) (1.242,0.333) (1.251,0.445) (1.259,0.528) (1.268,0.583) (1.277,0.615) (1.285,0.627) (1.294,0.623) (1.303,0.605) (1.311,0.574) (1.320,0.528) (1.329,0.464) (1.337,0.380) (1.346,0.275) (1.355,0.150) (1.363,0.008) (1.372,-0.142) (1.381,-0.292) (1.389,-0.430) (1.398,-0.545) (1.407,-0.629) (1.416,-0.675) (1.424,-0.680) (1.433,-0.646) (1.442,-0.578) (1.450,-0.483) (1.459,-0.371) (1.468,-0.251) (1.476,-0.130) (1.485,-0.016) (1.494,0.088) (1.502,0.178) (1.511,0.253) (1.520,0.312) (1.528,0.356) (1.537,0.383) (1.546,0.393) (1.554,0.385) (1.563,0.358) (1.572,0.314) (1.581,0.255) (1.589,0.185) (1.598,0.111) (1.607,0.038) (1.615,-0.026) (1.624,-0.076) (1.633,-0.109) (1.641,-0.123) (1.650,-0.122) (1.659,-0.109) (1.667,-0.090) (1.676,-0.072) (1.685,-0.061) (1.693,-0.059) (1.702,-0.067) (1.711,-0.083) (1.719,-0.101) (1.728,-0.115) (1.737,-0.118) (1.746,-0.105) (1.754,-0.074) (1.763,-0.026) (1.772,0.035) (1.780,0.101) (1.789,0.163) (1.798,0.210) (1.806,0.234) (1.815,0.229) (1.824,0.191) (1.832,0.125) (1.841,0.036) (1.850,-0.068) (1.858,-0.173) (1.867,-0.268) (1.876,-0.343) (1.884,-0.390) (1.893,-0.405) (1.902,-0.385) (1.911,-0.334) (1.919,-0.257) (1.928,-0.161) (1.937,-0.055) (1.945,0.052) (1.954,0.155) (1.963,0.245) (1.971,0.320) (1.980,0.376) (1.989,0.412) (1.997,0.428) (2.006,0.426) (2.015,0.408) (2.023,0.375) (2.032,0.330) (2.041,0.277) (2.049,0.216) (2.058,0.150) (2.067,0.079) (2.076,0.006) (2.084,-0.069) (2.093,-0.146) (2.102,-0.223) (2.110,-0.298) (2.119,-0.369) (2.128,-0.432) (2.136,-0.484) (2.145,-0.518) (2.154,-0.532) (2.162,-0.520) (2.171,-0.482) (2.180,-0.416) (2.188,-0.327) (2.197,-0.219) (2.206,-0.099) (2.214,0.024) (2.223,0.141) (2.232,0.244) (2.241,0.327) (2.249,0.387) (2.258,0.423) (2.267,0.437) (2.275,0.434) (2.284,0.417) (2.293,0.394) (2.301,0.369) (2.310,0.344) (2.319,0.319) (2.327,0.295) (2.336,0.267) (2.345,0.232) (2.353,0.187) (2.362,0.130) (2.371,0.061) (2.379,-0.020) (2.388,-0.109) (2.397,-0.201) (2.406,-0.291) (2.414,-0.373) (2.423,-0.444) (2.432,-0.501) (2.440,-0.540) (2.449,-0.561) (2.458,-0.564) (2.466,-0.547) (2.475,-0.511) (2.484,-0.456) (2.492,-0.380) (2.501,-0.283) (2.510,-0.166) (2.518,-0.033) (2.527,0.112) (2.536,0.262) (2.544,0.406) (2.553,0.535) (2.562,0.637) (2.571,0.706) (2.579,0.733) (2.588,0.718) (2.597,0.661) (2.605,0.569) (2.614,0.451) (2.623,0.316) (2.631,0.177) (2.640,0.043) (2.649,-0.079) (2.657,-0.183) (2.666,-0.269) (2.675,-0.337) (2.683,-0.389) (2.692,-0.428) (2.701,-0.456) (2.709,-0.472) (2.718,-0.477) (2.727,-0.467) (2.736,-0.439) (2.744,-0.390) (2.753,-0.320) (2.762,-0.230) (2.770,-0.124) (2.779,-0.011) (2.788,0.101) (2.796,0.202) (2.805,0.284) (2.814,0.339) (2.822,0.365) (2.831,0.362) (2.840,0.335) (2.848,0.290) (2.857,0.235) (2.866,0.179) (2.874,0.127) (2.883,0.083) (2.892,0.047) (2.901,0.018) (2.909,-0.008) (2.918,-0.035) (2.927,-0.067) (2.935,-0.104) (2.944,-0.146) (2.953,-0.188) (2.961,-0.224) (2.970,-0.246) (2.979,-0.249) (2.987,-0.226) (2.996,-0.177) (3.005,-0.105) (3.013,-0.014) (3.022,0.085) (3.031,0.181) (3.039,0.265) (3.048,0.327) (3.057,0.361) (3.066,0.363) (3.074,0.334) (3.083,0.279) (3.092,0.205) (3.100,0.119) (3.109,0.029) (3.118,-0.058) (3.126,-0.139) (3.135,-0.210) (3.144,-0.270) (3.152,-0.320) (3.161,-0.361) (3.170,-0.392) (3.178,-0.415) (3.187,-0.425) (3.196,-0.422) (3.204,-0.402) (3.213,-0.362) (3.222,-0.301) (3.231,-0.217) (3.239,-0.112) (3.248,0.010) (3.257,0.143) (3.265,0.279) (3.274,0.412) (3.283,0.532) (3.291,0.632) (3.300,0.705) (3.309,0.744) (3.317,0.747) (3.326,0.711) (3.335,0.637) (3.343,0.527) (3.352,0.385) (3.361,0.219) (3.369,0.037) (3.378,-0.151) (3.387,-0.334) (3.396,-0.501) (3.404,-0.641) (3.413,-0.745) (3.422,-0.808) (3.430,-0.827) (3.439,-0.801) (3.448,-0.735) (3.456,-0.636) (3.465,-0.512) (3.474,-0.374) (3.482,-0.232) (3.491,-0.095) (3.500,0.032) (3.508,0.144) (3.517,0.239) (3.526,0.318) (3.534,0.381) (3.543,0.432) (3.552,0.473) (3.561,0.504) (3.569,0.526) (3.578,0.538) (3.587,0.539) (3.595,0.526) (3.604,0.498) (3.613,0.454) (3.621,0.392) (3.630,0.314) (3.639,0.222) (3.647,0.118) (3.656,0.006) (3.665,-0.109) (3.673,-0.225) (3.682,-0.335) (3.691,-0.434) (3.699,-0.519) (3.708,-0.585) (3.717,-0.627) (3.726,-0.642) (3.734,-0.628) (3.743,-0.584) (3.752,-0.512) (3.760,-0.417) (3.769,-0.304) (3.778,-0.180) (3.786,-0.054) (3.795,0.065) (3.804,0.172) (3.812,0.260) (3.821,0.328) (3.830,0.376) (3.838,0.407) (3.847,0.425) (3.856,0.433) (3.864,0.437) (3.873,0.437) (3.882,0.432) (3.891,0.420) (3.899,0.396) (3.908,0.355) (3.917,0.291) (3.925,0.203) (3.934,0.092) (3.943,-0.037) (3.951,-0.175) (3.960,-0.311) (3.969,-0.430) (3.977,-0.520) (3.986,-0.571) (3.995,-0.577) (4.003,-0.538) (4.012,-0.458) (4.021,-0.347) (4.029,-0.219) (4.038,-0.086) (4.047,0.036) (4.056,0.138) (4.064,0.212) (4.073,0.256) (4.082,0.273) (4.090,0.267) (4.099,0.246) (4.108,0.218) (4.116,0.188) (4.125,0.160) (4.134,0.135) (4.142,0.113) (4.151,0.089) (4.160,0.062) (4.168,0.027) (4.177,-0.016) (4.186,-0.065) (4.194,-0.118) (4.203,-0.169) (4.212,-0.212) (4.221,-0.242) (4.229,-0.255) (4.238,-0.249) (4.247,-0.224) (4.255,-0.183) (4.264,-0.129) (4.273,-0.069) (4.281,-0.006) (4.290,0.057) (4.299,0.117) (4.307,0.174) (4.316,0.227) (4.325,0.278) (4.333,0.325) (4.342,0.366) (4.351,0.400) (4.359,0.419) (4.368,0.420) (4.377,0.395) (4.386,0.342) (4.394,0.258) (4.403,0.144) (4.412,0.006) (4.420,-0.147) (4.429,-0.305) (4.438,-0.456) (4.446,-0.588) (4.455,-0.690) (4.464,-0.754) (4.472,-0.776) (4.481,-0.756) (4.490,-0.696) (4.498,-0.601) (4.507,-0.477) (4.516,-0.332) (4.524,-0.172) (4.533,-0.003) (4.542,0.167) (4.551,0.335) (4.559,0.495) (4.568,0.641) (4.577,0.767) (4.585,0.866) (4.594,0.931) (4.603,0.956) (4.611,0.937) (4.620,0.872) (4.629,0.760) (4.637,0.606) (4.646,0.419) (4.655,0.207) (4.663,-0.017) (4.672,-0.239) (4.681,-0.447) (4.689,-0.631) (4.698,-0.781) (4.707,-0.892) (4.716,-0.960) (4.724,-0.985) (4.733,-0.968) (4.742,-0.913) (4.750,-0.823) (4.759,-0.703) (4.768,-0.559) (4.776,-0.396) (4.785,-0.220) (4.794,-0.036) (4.802,0.147) (4.811,0.324) (4.820,0.486) (4.828,0.627) (4.837,0.741) (4.846,0.822) (4.854,0.867) (4.863,0.874) (4.872,0.845) (4.881,0.780) (4.889,0.685) (4.898,0.564) (4.907,0.423) (4.915,0.270) (4.924,0.110) (4.933,-0.048) (4.941,-0.198) (4.950,-0.333) (4.959,-0.450) (4.967,-0.542) (4.976,-0.608) (4.985,-0.645) (4.993,-0.655) (5.002,-0.639) (5.011,-0.600) (5.019,-0.544) (5.028,-0.474) (5.037,-0.396) (5.046,-0.311) (5.054,-0.223) (5.063,-0.133) (5.072,-0.040) (5.080,0.056) (5.089,0.155) (5.098,0.258) (5.106,0.360) (5.115,0.457) (5.124,0.542) (5.132,0.607) (5.141,0.644) (5.150,0.645) (5.158,0.604) (5.167,0.522) (5.176,0.402) (5.184,0.251) (5.193,0.082) (5.202,-0.092) (5.211,-0.254) (5.219,-0.390) (5.228,-0.490) (5.237,-0.546) (5.245,-0.556) (5.254,-0.524) (5.263,-0.458) (5.271,-0.368) (5.280,-0.264) (5.289,-0.159) (5.297,-0.060) (5.306,0.027) (5.315,0.099) (5.323,0.157) (5.332,0.201) (5.341,0.237) (5.349,0.264) (5.358,0.286) (5.367,0.300) (5.376,0.306) (5.384,0.301) (5.393,0.280) (5.402,0.243) (5.410,0.189) (5.419,0.119) (5.428,0.038) (5.436,-0.051) (5.445,-0.139) (5.454,-0.222) (5.462,-0.293) (5.471,-0.349) (5.480,-0.389) (5.488,-0.410) (5.497,-0.416) (5.506,-0.406) (5.514,-0.381) (5.523,-0.341) (5.532,-0.287) (5.541,-0.217) (5.549,-0.131) (5.558,-0.029) (5.567,0.088) (5.575,0.215) (5.584,0.344) (5.593,0.467) (5.601,0.573) (5.610,0.654) (5.619,0.699) (5.627,0.705) (5.636,0.670) (5.645,0.596) (5.653,0.489) (5.662,0.359) (5.671,0.216) (5.679,0.070) (5.688,-0.070) (5.697,-0.199) (5.706,-0.315) (5.714,-0.418) (5.723,-0.510) (5.732,-0.594) (5.740,-0.671) (5.749,-0.740) (5.758,-0.799) (5.766,-0.839) (5.775,-0.854) (5.784,-0.832) (5.792,-0.767) (5.801,-0.651) (5.810,-0.484) (5.818,-0.271) (5.827,-0.022) (5.836,0.249) (5.844,0.523) (5.853,0.781) (5.862,1.002) (5.871,1.172) (5.879,1.278) (5.888,1.313) (5.897,1.276) (5.905,1.173) (5.914,1.011) (5.923,0.804) (5.931,0.563) (5.940,0.302) (5.949,0.036) (5.957,-0.225) (5.966,-0.469) (5.975,-0.689) (5.983,-0.876) (5.992,-1.024) (6.001,-1.129) (6.009,-1.187) (6.018,-1.195) (6.027,-1.153) (6.036,-1.064) (6.044,-0.931) (6.053,-0.760) (6.062,-0.559) (6.070,-0.338) (6.079,-0.105) (6.088,0.128) (6.096,0.351) (6.105,0.557) (6.114,0.735) (6.122,0.881) (6.131,0.988) (6.140,1.054) (6.148,1.075) (6.157,1.052) (6.166,0.985) (6.174,0.877) (6.183,0.732) (6.192,0.556) (6.201,0.359) (6.209,0.148) (6.218,-0.065) (6.227,-0.271) (6.235,-0.460) (6.244,-0.622) (6.253,-0.753) (6.261,-0.846) (6.270,-0.899) (6.279,-0.912) (6.287,-0.887) (6.296,-0.825) (6.305,-0.731) (6.313,-0.608) (6.322,-0.462) (6.331,-0.297) (6.339,-0.121) (6.348,0.062) (6.357,0.241) (6.366,0.410) (6.374,0.559) (6.383,0.680) (6.392,0.765) (6.400,0.809) (6.409,0.810) (6.418,0.766) (6.426,0.682) (6.435,0.563) (6.444,0.417) (6.452,0.254) (6.461,0.084) (6.470,-0.084) (6.478,-0.243) (6.487,-0.384) (6.496,-0.504) (6.504,-0.599) (6.513,-0.666) (6.522,-0.703) (6.531,-0.708) (6.539,-0.680) (6.548,-0.618) (6.557,-0.523) (6.565,-0.396) (6.574,-0.243) (6.583,-0.069) (6.591,0.116) (6.600,0.301)};
  \draw[tealblue!85!black,line width=.45pt] plot coordinates {(0.000,0.620) (0.009,0.595) (0.017,0.524) (0.026,0.415) (0.035,0.282) (0.043,0.140) (0.052,0.004) (0.061,-0.113) (0.069,-0.203) (0.078,-0.260) (0.087,-0.287) (0.096,-0.287) (0.104,-0.271) (0.113,-0.245) (0.122,-0.217) (0.130,-0.195) (0.139,-0.181) (0.148,-0.174) (0.156,-0.172) (0.165,-0.171) (0.174,-0.168) (0.182,-0.157) (0.191,-0.138) (0.200,-0.111) (0.208,-0.077) (0.217,-0.041) (0.226,-0.005) (0.234,0.028) (0.243,0.053) (0.252,0.072) (0.261,0.085) (0.269,0.093) (0.278,0.100) (0.287,0.107) (0.295,0.117) (0.304,0.129) (0.313,0.142) (0.321,0.157) (0.330,0.168) (0.339,0.176) (0.347,0.178) (0.356,0.174) (0.365,0.163) (0.373,0.148) (0.382,0.131) (0.391,0.111) (0.399,0.092) (0.408,0.072) (0.417,0.051) (0.426,0.026) (0.434,-0.004) (0.443,-0.040) (0.452,-0.085) (0.460,-0.136) (0.469,-0.191) (0.478,-0.246) (0.486,-0.295) (0.495,-0.332) (0.504,-0.352) (0.512,-0.353) (0.521,-0.332) (0.530,-0.291) (0.538,-0.233) (0.547,-0.164) (0.556,-0.090) (0.564,-0.017) (0.573,0.049) (0.582,0.105) (0.591,0.148) (0.599,0.179) (0.608,0.199) (0.617,0.211) (0.625,0.219) (0.634,0.225) (0.643,0.231) (0.651,0.238) (0.660,0.245) (0.669,0.250) (0.677,0.252) (0.686,0.248) (0.695,0.235) (0.703,0.213) (0.712,0.179) (0.721,0.135) (0.729,0.081) (0.738,0.019) (0.747,-0.050) (0.756,-0.121) (0.764,-0.191) (0.773,-0.257) (0.782,-0.314) (0.790,-0.358) (0.799,-0.387) (0.808,-0.396) (0.816,-0.385) (0.825,-0.354) (0.834,-0.304) (0.842,-0.239) (0.851,-0.164) (0.860,-0.084) (0.868,-0.006) (0.877,0.064) (0.886,0.123) (0.894,0.168) (0.903,0.198) (0.912,0.213) (0.921,0.216) (0.929,0.211) (0.938,0.200) (0.947,0.187) (0.955,0.172) (0.964,0.157) (0.973,0.141) (0.981,0.124) (0.990,0.104) (0.999,0.082) (1.007,0.059) (1.016,0.036) (1.025,0.017) (1.033,0.004) (1.042,0.001) (1.051,0.007) (1.059,0.023) (1.068,0.045) (1.077,0.067) (1.086,0.084) (1.094,0.087) (1.103,0.073) (1.112,0.037) (1.120,-0.020) (1.129,-0.095) (1.138,-0.181) (1.146,-0.267) (1.155,-0.343) (1.164,-0.399) (1.172,-0.426) (1.181,-0.421) (1.190,-0.383) (1.198,-0.317) (1.207,-0.230) (1.216,-0.132) (1.224,-0.033) (1.233,0.059) (1.242,0.135) (1.251,0.195) (1.259,0.237) (1.268,0.264) (1.277,0.282) (1.285,0.296) (1.294,0.308) (1.303,0.321) (1.311,0.334) (1.320,0.342) (1.329,0.342) (1.337,0.327) (1.346,0.293) (1.355,0.238) (1.363,0.163) (1.372,0.073) (1.381,-0.027) (1.389,-0.126) (1.398,-0.217) (1.407,-0.291) (1.416,-0.343) (1.424,-0.369) (1.433,-0.369) (1.442,-0.348) (1.450,-0.312) (1.459,-0.265) (1.468,-0.215) (1.476,-0.167) (1.485,-0.123) (1.494,-0.086) (1.502,-0.054) (1.511,-0.027) (1.520,-0.003) (1.528,0.020) (1.537,0.041) (1.546,0.060) (1.554,0.077) (1.563,0.089) (1.572,0.096) (1.581,0.098) (1.589,0.096) (1.598,0.094) (1.607,0.095) (1.615,0.101) (1.624,0.116) (1.633,0.140) (1.641,0.171) (1.650,0.205) (1.659,0.235) (1.667,0.256) (1.676,0.260) (1.685,0.243) (1.693,0.202) (1.702,0.139) (1.711,0.060) (1.719,-0.029) (1.728,-0.117) (1.737,-0.194) (1.746,-0.253) (1.754,-0.286) (1.763,-0.292) (1.772,-0.274) (1.780,-0.237) (1.789,-0.188) (1.798,-0.139) (1.806,-0.097) (1.815,-0.070) (1.824,-0.060) (1.832,-0.068) (1.841,-0.091) (1.850,-0.121) (1.858,-0.150) (1.867,-0.171) (1.876,-0.176) (1.884,-0.160) (1.893,-0.121) (1.902,-0.062) (1.911,0.015) (1.919,0.102) (1.928,0.191) (1.937,0.274) (1.945,0.344) (1.954,0.396) (1.963,0.425) (1.971,0.429) (1.980,0.410) (1.989,0.369) (1.997,0.310) (2.006,0.238) (2.015,0.158) (2.023,0.075) (2.032,-0.007) (2.041,-0.082) (2.049,-0.149) (2.058,-0.204) (2.067,-0.247) (2.076,-0.279) (2.084,-0.299) (2.093,-0.310) (2.102,-0.314) (2.110,-0.312) (2.119,-0.305) (2.128,-0.293) (2.136,-0.275) (2.145,-0.250) (2.154,-0.215) (2.162,-0.170) (2.171,-0.113) (2.180,-0.047) (2.188,0.027) (2.197,0.104) (2.206,0.178) (2.214,0.242) (2.223,0.290) (2.232,0.317) (2.241,0.321) (2.249,0.302) (2.258,0.262) (2.267,0.208) (2.275,0.146) (2.284,0.084) (2.293,0.031) (2.301,-0.009) (2.310,-0.031) (2.319,-0.035) (2.327,-0.023) (2.336,-0.001) (2.345,0.028) (2.353,0.055) (2.362,0.077) (2.371,0.089) (2.379,0.088) (2.388,0.075) (2.397,0.050) (2.406,0.017) (2.414,-0.024) (2.423,-0.068) (2.432,-0.115) (2.440,-0.161) (2.449,-0.208) (2.458,-0.251) (2.466,-0.290) (2.475,-0.321) (2.484,-0.342) (2.492,-0.347) (2.501,-0.333) (2.510,-0.297) (2.518,-0.239) (2.527,-0.160) (2.536,-0.065) (2.544,0.040) (2.553,0.146) (2.562,0.244) (2.571,0.324) (2.579,0.382) (2.588,0.412) (2.597,0.415) (2.605,0.395) (2.614,0.355) (2.623,0.305) (2.631,0.250) (2.640,0.197) (2.649,0.150) (2.657,0.110) (2.666,0.076) (2.675,0.045) (2.683,0.011) (2.692,-0.027) (2.701,-0.072) (2.709,-0.124) (2.718,-0.180) (2.727,-0.234) (2.736,-0.281) (2.744,-0.315) (2.753,-0.331) (2.762,-0.326) (2.770,-0.303) (2.779,-0.264) (2.788,-0.214) (2.796,-0.162) (2.805,-0.113) (2.814,-0.072) (2.822,-0.042) (2.831,-0.022) (2.840,-0.010) (2.848,0.001) (2.857,0.016) (2.866,0.039) (2.874,0.073) (2.883,0.117) (2.892,0.169) (2.901,0.222) (2.909,0.269) (2.918,0.303) (2.927,0.316) (2.935,0.307) (2.944,0.275) (2.953,0.224) (2.961,0.160) (2.970,0.092) (2.979,0.029) (2.987,-0.022) (2.996,-0.057) (3.005,-0.073) (3.013,-0.073) (3.022,-0.063) (3.031,-0.048) (3.039,-0.035) (3.048,-0.032) (3.057,-0.041) (3.066,-0.063) (3.074,-0.097) (3.083,-0.137) (3.092,-0.178) (3.100,-0.213) (3.109,-0.236) (3.118,-0.246) (3.126,-0.239) (3.135,-0.218) (3.144,-0.186) (3.152,-0.147) (3.161,-0.106) (3.170,-0.067) (3.178,-0.034) (3.187,-0.006) (3.196,0.017) (3.204,0.037) (3.213,0.057) (3.222,0.080) (3.231,0.107) (3.239,0.141) (3.248,0.179) (3.257,0.221) (3.265,0.263) (3.274,0.301) (3.283,0.332) (3.291,0.351) (3.300,0.355) (3.309,0.341) (3.317,0.309) (3.326,0.259) (3.335,0.190) (3.343,0.106) (3.352,0.009) (3.361,-0.095) (3.369,-0.200) (3.378,-0.301) (3.387,-0.389) (3.396,-0.458) (3.404,-0.502) (3.413,-0.517) (3.422,-0.500) (3.430,-0.452) (3.439,-0.377) (3.448,-0.280) (3.456,-0.171) (3.465,-0.059) (3.474,0.047) (3.482,0.139) (3.491,0.208) (3.500,0.253) (3.508,0.273) (3.517,0.270) (3.526,0.248) (3.534,0.215) (3.543,0.175) (3.552,0.137) (3.561,0.104) (3.569,0.080) (3.578,0.066) (3.587,0.063) (3.595,0.067) (3.604,0.077) (3.613,0.089) (3.621,0.102) (3.630,0.111) (3.639,0.116) (3.647,0.114) (3.656,0.104) (3.665,0.087) (3.673,0.062) (3.682,0.029) (3.691,-0.010) (3.699,-0.053) (3.708,-0.098) (3.717,-0.141) (3.726,-0.179) (3.734,-0.209) (3.743,-0.228) (3.752,-0.237) (3.760,-0.234) (3.769,-0.222) (3.778,-0.203) (3.786,-0.182) (3.795,-0.162) (3.804,-0.144) (3.812,-0.131) (3.821,-0.121) (3.830,-0.111) (3.838,-0.096) (3.847,-0.071) (3.856,-0.033) (3.864,0.022) (3.873,0.091) (3.882,0.172) (3.891,0.258) (3.899,0.340) (3.908,0.407) (3.917,0.450) (3.925,0.462) (3.934,0.439) (3.943,0.383) (3.951,0.299) (3.960,0.196) (3.969,0.087) (3.977,-0.016) (3.986,-0.103) (3.995,-0.167) (4.003,-0.204) (4.012,-0.216) (4.021,-0.209) (4.029,-0.190) (4.038,-0.169) (4.047,-0.155) (4.056,-0.153) (4.064,-0.166) (4.073,-0.192) (4.082,-0.226) (4.090,-0.259) (4.099,-0.284) (4.108,-0.293) (4.116,-0.280) (4.125,-0.243) (4.134,-0.184) (4.142,-0.109) (4.151,-0.024) (4.160,0.062) (4.168,0.142) (4.177,0.209) (4.186,0.259) (4.194,0.292) (4.203,0.308) (4.212,0.311) (4.221,0.303) (4.229,0.288) (4.238,0.267) (4.247,0.242) (4.255,0.211) (4.264,0.174) (4.273,0.131) (4.281,0.081) (4.290,0.025) (4.299,-0.031) (4.307,-0.085) (4.316,-0.131) (4.325,-0.164) (4.333,-0.181) (4.342,-0.180) (4.351,-0.163) (4.359,-0.134) (4.368,-0.100) (4.377,-0.066) (4.386,-0.041) (4.394,-0.028) (4.403,-0.032) (4.412,-0.051) (4.420,-0.083) (4.429,-0.122) (4.438,-0.162) (4.446,-0.195) (4.455,-0.216) (4.464,-0.220) (4.472,-0.207) (4.481,-0.177) (4.490,-0.133) (4.498,-0.079) (4.507,-0.021) (4.516,0.038) (4.524,0.094) (4.533,0.146) (4.542,0.194) (4.551,0.237) (4.559,0.275) (4.568,0.310) (4.577,0.338) (4.585,0.359) (4.594,0.369) (4.603,0.365) (4.611,0.342) (4.620,0.300) (4.629,0.238) (4.637,0.158) (4.646,0.064) (4.655,-0.037) (4.663,-0.138) (4.672,-0.232) (4.681,-0.312) (4.689,-0.373) (4.698,-0.412) (4.707,-0.428) (4.716,-0.421) (4.724,-0.396) (4.733,-0.355) (4.742,-0.303) (4.750,-0.245) (4.759,-0.183) (4.768,-0.121) (4.776,-0.059) (4.785,-0.001) (4.794,0.055) (4.802,0.106) (4.811,0.151) (4.820,0.189) (4.828,0.219) (4.837,0.240) (4.846,0.250) (4.854,0.250) (4.863,0.241) (4.872,0.222) (4.881,0.198) (4.889,0.169) (4.898,0.138) (4.907,0.107) (4.915,0.078) (4.924,0.052) (4.933,0.031) (4.941,0.015) (4.950,0.004) (4.959,-0.002) (4.967,-0.004) (4.976,-0.004) (4.985,-0.002) (4.993,-0.002) (5.002,-0.005) (5.011,-0.015) (5.019,-0.034) (5.028,-0.063) (5.037,-0.101) (5.046,-0.149) (5.054,-0.200) (5.063,-0.251) (5.072,-0.294) (5.080,-0.324) (5.089,-0.333) (5.098,-0.317) (5.106,-0.277) (5.115,-0.212) (5.124,-0.129) (5.132,-0.036) (5.141,0.058) (5.150,0.143) (5.158,0.210) (5.167,0.253) (5.176,0.271) (5.184,0.265) (5.193,0.241) (5.202,0.205) (5.211,0.169) (5.219,0.139) (5.228,0.122) (5.237,0.122) (5.245,0.137) (5.254,0.163) (5.263,0.193) (5.271,0.217) (5.280,0.227) (5.289,0.216) (5.297,0.181) (5.306,0.123) (5.315,0.045) (5.323,-0.046) (5.332,-0.141) (5.341,-0.230) (5.349,-0.307) (5.358,-0.364) (5.367,-0.399) (5.376,-0.411) (5.384,-0.402) (5.393,-0.376) (5.402,-0.337) (5.410,-0.288) (5.419,-0.233) (5.428,-0.173) (5.436,-0.109) (5.445,-0.043) (5.454,0.026) (5.462,0.095) (5.471,0.163) (5.480,0.225) (5.488,0.276) (5.497,0.314) (5.506,0.334) (5.514,0.335) (5.523,0.318) (5.532,0.286) (5.541,0.243) (5.549,0.195) (5.558,0.149) (5.567,0.107) (5.575,0.074) (5.584,0.049) (5.593,0.031) (5.601,0.015) (5.610,-0.002) (5.619,-0.024) (5.627,-0.054) (5.636,-0.090) (5.645,-0.131) (5.653,-0.172) (5.662,-0.205) (5.671,-0.225) (5.679,-0.227) (5.688,-0.210) (5.697,-0.175) (5.706,-0.127) (5.714,-0.074) (5.723,-0.024) (5.732,0.012) (5.740,0.028) (5.749,0.020) (5.758,-0.011) (5.766,-0.060) (5.775,-0.118) (5.784,-0.174) (5.792,-0.215) (5.801,-0.232) (5.810,-0.218) (5.818,-0.170) (5.827,-0.091) (5.836,0.012) (5.844,0.128) (5.853,0.245) (5.862,0.349) (5.871,0.431) (5.879,0.482) (5.888,0.498) (5.897,0.480) (5.905,0.431) (5.914,0.357) (5.923,0.268) (5.931,0.170) (5.940,0.071) (5.949,-0.023) (5.957,-0.107) (5.966,-0.180) (5.975,-0.241) (5.983,-0.288) (5.992,-0.323) (6.001,-0.345) (6.009,-0.356) (6.018,-0.355) (6.027,-0.342) (6.036,-0.318) (6.044,-0.285) (6.053,-0.243) (6.062,-0.196) (6.070,-0.145) (6.079,-0.092) (6.088,-0.041) (6.096,0.008) (6.105,0.053) (6.114,0.094) (6.122,0.131) (6.131,0.162) (6.140,0.189) (6.148,0.211) (6.157,0.228) (6.166,0.238) (6.174,0.241) (6.183,0.237) (6.192,0.225) (6.201,0.207) (6.209,0.184) (6.218,0.157) (6.227,0.128) (6.235,0.100) (6.244,0.072) (6.253,0.046) (6.261,0.022) (6.270,-0.002) (6.279,-0.027) (6.287,-0.052) (6.296,-0.080) (6.305,-0.110) (6.313,-0.139) (6.322,-0.167) (6.331,-0.191) (6.339,-0.209) (6.348,-0.217) (6.357,-0.217) (6.366,-0.208) (6.374,-0.191) (6.383,-0.168) (6.392,-0.143) (6.400,-0.118) (6.409,-0.096) (6.418,-0.075) (6.426,-0.057) (6.435,-0.040) (6.444,-0.022) (6.452,-0.000) (6.461,0.027) (6.470,0.059) (6.478,0.096) (6.487,0.134) (6.496,0.172) (6.504,0.205) (6.513,0.230) (6.522,0.245) (6.531,0.249) (6.539,0.243) (6.548,0.228) (6.557,0.208) (6.565,0.185) (6.574,0.163) (6.583,0.142) (6.591,0.121) (6.600,0.099)};
  \draw[-{Stealth[length=1.8mm]},ink!70] (0,0)--(7.0,0) node[below]{$s$};
  \draw[ink!70] (0,-1.9)--(0,2.1);
  \node[anchor=north,align=center] at (3.3,-2.1) {all zeros on the line: stays in the band\\ one zero at $0.7+18\ii$: leaves every band};
 \end{scope}
 \begin{scope}[xshift=8.3cm]
  \node[anchor=west,font=\footnotesize\bfseries] at (-0.2,2.45) {(b) realization: dimensions};
  \draw[-{Stealth[length=1.8mm]},ink!70] (-0.2,-0.9)--(6.7,-0.9) node[below]{$t$};
  \node[anchor=west] at (-0.2,1.72) {eigenvalues of $D$ on harmonic forms};
  \draw[ink!30] (-0.2,1.0)--(6.5,1.0);
  \node[anchor=north,align=center] at (3.1,-2.1) {frequencies of the degree, $m(t)$\\ $=$ dimensions of eigenspaces};
  \draw[ink!45,densely dotted,thick] (0.448,-0.8)--(0.448,0.75);
  \fill[tealblue] (0.448,-0.9) circle(2.1pt);
  \draw[ink,line width=1.5pt] (0.448,0.78)--(0.448,1.22);
  \draw[ink!45,densely dotted,thick] (1.895,-0.8)--(1.895,0.75);
  \fill[tealblue] (1.895,-0.9) circle(2.1pt);
  \draw[ink,line width=1.5pt] (1.895,0.78)--(1.895,1.22);
  \draw[ink!45,densely dotted,thick] (2.732,-0.8)--(2.732,0.75);
  \fill[tealblue] (2.732,-0.9) circle(2.1pt);
  \draw[ink,line width=1.5pt] (2.732,0.78)--(2.732,1.22);
  \draw[ink!45,densely dotted,thick] (3.869,-0.8)--(3.869,0.75);
  \fill[tealblue] (3.869,-0.9) circle(2.1pt);
  \draw[ink,line width=1.5pt] (3.869,0.78)--(3.869,1.22);
  \draw[ink!45,densely dotted,thick] (4.396,-0.8)--(4.396,0.75);
  \fill[tealblue] (4.396,-0.9) circle(2.1pt);
  \draw[ink,line width=1.5pt] (4.396,0.78)--(4.396,1.22);
  \draw[ink!45,densely dotted,thick] (5.373,-0.8)--(5.373,0.75);
  \fill[tealblue] (5.373,-0.9) circle(2.1pt);
  \draw[ink,line width=1.5pt] (5.373,0.78)--(5.373,1.22);
  \draw[ink!45,densely dotted,thick] (6.073,-0.8)--(6.073,0.75);
  \fill[tealblue] (6.073,-0.9) circle(2.1pt);
  \draw[ink,line width=1.5pt] (6.073,0.78)--(6.073,1.22);
  \draw[ink!60] (0.630,-1.02)--(0.630,-1.12) node[below=-1pt]{$15$};
  \draw[ink!60] (1.680,-1.02)--(1.680,-1.12) node[below=-1pt]{$20$};
  \draw[ink!60] (2.730,-1.02)--(2.730,-1.12) node[below=-1pt]{$25$};
  \draw[ink!60] (3.780,-1.02)--(3.780,-1.12) node[below=-1pt]{$30$};
  \draw[ink!60] (4.830,-1.02)--(4.830,-1.12) node[below=-1pt]{$35$};
  \draw[ink!60] (5.880,-1.02)--(5.880,-1.12) node[below=-1pt]{$40$};
 \end{scope}
\end{tikzpicture}
\caption{Two different statements about zeros. (a) A zero with real part $\beta$ contributes a term of size $\ee^{(\beta-1/2)s}$ to a prime sum translated by time $s$. Dark: a model sum $\sum_\gamma(\frac14+\gamma^2)^{-1}\cos\gamma s$ over the first seven zeros $\frac12+\ii\gamma$ of $\zeta$. Light: the same with a hypothetical zero $0.7+18\ii$ and its mirror image. For a nontrivial representation the positivity of energies confines the corresponding sum to a band, and so excludes the light behaviour; see \eqref{eq:twosign}. (b) Once the frequencies are known to be real, one asks for a space in which they are eigenvalues. The ticks are again the first ordinates $\gamma$. Self-adjointness belongs to (b).}\label{fig:location}
\end{figure}

\subsection{Counting by degrees}\label{subsec:count}
\Cref{ex:coincidence} suggests the strategy: impose conditions, compute the degree of what remains, and read off the primes. Fix a marked level with compact group $G$ and an order profile $P(x,g)\ge0$. Let $h_w(P)\in\R\cup\{+\infty\}$ be minus the degree of the kernel $K_w(P)$ of \cref{subsec:sections}, and put $\mu=\int P\,\dd x\,\dd g$, $\nu=\int\ee^xP\,\dd x\,\dd g$, where $\dd g$ is the Haar measure of total mass one. One computes that $h_w(P)-(w-\mu)\nu$ does not depend on $w>\mu$ and is nonnegative. Call it the \emph{energy} $E$; it is a function of $F_P=\ee^{x/2}P$. Its nonnegativity comes from the vanishing of section spaces with more conditions than their rank \cite[\S\S10, 11]{ATC-I}. Arguments with sections having prescribed multiple zeros are also the basis of the method of Stepanov and Bombieri for curves over finite fields \cite{Stepanov1969,Bombieri1973}.

\begin{theorem}[{Degree formula, combined from \cite[Thms.~1.2, 12.2, 14.1 and~15.1]{ATC-I}}]\label{thm:degree}
For every irreducible unitary representation $\rho$ of $G$ there is a locally finite family of integers $m_\rho(t)\geq0$, $t\in\R$, such that for all bounded Borel functions $P\ge0$ with bounded support in $x$ and all $w>\mu$ (both sides may be $+\infty$)
\begin{equation}\label{eq:degree}
 h_w(P)=(w-\mu)\nu+\frac12\sum_{\rho}\sum_{t\in\R}m_\rho(t)\,\Bigl\|\int \ee^{(\frac12+\ii t)x}P(x,g)\,\rho(g)^{-1}\,\dd x\,\dd g\Bigr\|_{\mathrm{HS}}^2 .
\end{equation}
For a continuous finite-dimensional representation $X$ of $G$ put $m_X(t)=\sum_\rho\dim\Hom_G(\rho,X)\,m_\rho(t)$. Let $(h_p)$ be the classes of the level. The Euler product $\prod_p\det(1-p^{-s}X(h_p))^{-1}$ over the primes retained by the level continues meromorphically to $\Re s>0$, with divisor
\[
 \sum_tm_X(t)\,[\tfrac12+\ii t]-\dim X^G\,[1].
\]
\end{theorem}

The zeros are the frequencies at which the degree of a space of sections responds to the placement of the conditions. We indicate why, following \cite[\S\S12--15]{ATC-I}.

\emph{The prime side.} Let $U$ and $U'$ be two functions $\ee^{x/2}P$, $\ee^{x/2}P'$ with disjoint supports. The overlap \eqref{eq:overlap} at the primes bounds the energy of their sum:
\begin{equation}\label{eq:mixed}
 E(U+U')\le E(U)+E(U')+2B(U,U')
\end{equation}
\cite[Prop.~12.1]{ATC-I}, where $2B(U,U')$ is the contribution of the product $\mu\nu$ minus the sum over the returns $j\log p$ with the weights $(\log p)p^{-j/2}$ of \eqref{eq:explicit}. For the trivial representation these are the terms of \eqref{eq:explicit} other than the sum over zeros, up to the treatment of the infinite place.

\emph{Why the frequencies are real.} A translation $T_s$ of $U'=\ee^{x/2}P'$ (and not of $P'$) does not change its energy, since the factor $\ee^x$ in the degrees has been absorbed. The left side of \eqref{eq:mixed} is nonnegative. So if $U$ and $U'$ have finite energy, then $B(U,T_sU')\ge-c$ with $c$ independent of $s$, as soon as $|s|$ is so large that the supports are disjoint. Now take $U=U_0+U_\rho$ and $U'=U_0'\pm U'_\rho$, where $U_0,U'_0$ do not depend on $g$, while $U_\rho,U_\rho'$ are real, belong to the sum of a nontrivial irreducible $\rho$ and its dual, and are so small that $U$ and $U'$ are nonnegative for both signs. After averaging over conjugation in $G$ the mixed terms vanish by orthogonality, and the two signs give
\begin{equation}\label{eq:twosign}
 |B(U_\rho,T_sU_\rho')|\ \le\ c+B(U_0,T_sU_0').
\end{equation}
If the scalar term on the right is bounded in $s$, so is the prime sum for $\rho$. A zero with real part $\beta>\frac12$ in the Euler product of $\rho$ would contribute a term of size $\ee^{(\beta-1/2)|s|}$, for every test that detects it. The source argues directly: from the bounds for enough tests it deduces that the Fourier transform of the prime sums is a tempered signed measure $D_\rho$ on the \emph{real} line, with nonnegative atoms \cite[Lemma~12.3]{ATC-I}. The continuation of the Euler product and the position of its zeros follow in \cite[Thm.~15.1]{ATC-I}. The bound for the scalar term is not proved on the curve. It is taken from the location of the zeros of $\zeta$, that is, from \cite[Thm.~1.1]{OAI-ERH}, by way of \cite[Prop.~8.9]{ATC-I}.

\emph{Why the multiplicities are integers.} Let $N_\rho$ be the atomic part of $D_\rho$, suitably normalized. Positivity of the energy and an argument with triple convolutions show that only this part enters the degree formula \cite[Thm.~12.2, Lemma~12.4]{ATC-I}. An atom of mass $\frac32$ would be a residue $\frac32$ of a logarithmic derivative; the function itself would then behave like $(s-s_0)^{3/2}$ and have a branch point, not a zero. It is excluded by means of powers of the curve, that is, tensor products of section spaces. Conditions concentrated at one frequency on $r$ independent copies of the curve give a space of sections whose limiting rank is
\[
 k(k-1)\cdots(k-r+1),
\]
where $k$ is the mass (for $\rho$ of real type at $t=0$, half the mass). Ranks are nonnegative for every $r$, so $k$ is an integer \cite[Thm.~14.1]{ATC-I}. For $k=\frac32$ and $r=3$ the value would be $\frac32\cdot\frac12\cdot(-\frac12)<0$.

\begin{example}[The trivial coefficient over $\Q$]\label{ex:zeta}
For $G=1$ the marked level retains every prime and $N_1=\sum_\gamma\delta_\gamma$ runs over the ordinates of the zeros of $\zeta$. If $P=b$ on $[\alpha,\beta]$ and $0$ elsewhere, \eqref{eq:degree} reads
\[
 h_w(P)=(w-\mu)\nu+\frac{b^2}2\sum_{\gamma}\Bigl|\frac{\ee^{z_\gamma\beta}-\ee^{z_\gamma\alpha}}{z_\gamma}\Bigr|^2,\quad z_\gamma=\tfrac12+\ii\gamma,\qquad \mu=b(\beta-\alpha),\quad\nu=b(\ee^\beta-\ee^\alpha).
\]
The degree of a space of sections with one interval of vanishing thus involves all zeros of $\zeta$. But this scalar case is not a route to the Riemann hypothesis: the source obtains it from the known critical line and the explicit formula.
\end{example}

\subsection{The Hilbert space of harmonic forms}\label{subsec:hilbert}
The integers $m_\rho(t)$ are so far only numbers attached to degrees. Paper~II \cite{ATC-II} finds a Hilbert space in which they are dimensions. It uses a fixed auxiliary elliptic curve
\[
 M:\ y^2=x^3-x ,
\]
chosen for its complex multiplication by $\ii$; it has nothing to do with the $L$-function under study.

Over a function field $k(D)$, a point of the constant curve $M$ is a map $P\colon D\to M$, its height is $\deg P^*\OO_M([0])$, and $P$ can be recovered from the exact tensor functor $P^*$. An \emph{elliptic family} on the tensor curve imitates this: it is a linear exact functor from vector bundles on the powers of $M$ (with compatible division by integers) to bundles of the arithmetic system \cite[Def.~3.3]{ATC-II}. It is called a synthetic point of $M^n$, and has a height
\[
 q=\frac{d(\text{image of }\OO_M([0]))-d(\text{image of }\OO_M)}{\text{rank of the image of }\OO_M}\ \ge0 .
\]
For two families the height of the difference of independent copies defines a pairing by polarization, $2\Re(v,v')=q+q'-q_{v-v'}$ \cite[Thm.~3.6]{ATC-II}. Its positivity is not assumed. Averaging $n$ independent copies of each of several families gives points whose matrix of heights is $B+\frac1n(A-B)$, where $B$ is the matrix of the pairing and $A$ that of the heights. Heights are nonnegative, so for $n\to\infty$ the form $B$ is positive semidefinite \cite[Prop.~3.5, Lemma~3.7]{ATC-II}. Its null space is divided out, and completion gives a Hilbert space $\cH$, with a complex structure from $[\ii]$.

A family of height $q$ with vector $v$ has $\|v\|^2\le q$, and the excess $q-\|v\|^2$ is divided by $n$ when $n$ independent copies are averaged. In the limit every $h\in\cH$ therefore gives a well-defined section over $Y$ with values in (completed) points of $M$. Certain pairs of such sections, built from $h$ and $Jh$ with an antiunitary operator $J$, $J^2=-1$, are called \emph{harmonic one-forms} \cite[Def.~22.2, Thm.~22.3]{ATC-II}. The name is a definition: there is no Laplace operator, and the authors ``make no claim about unrestricted sheaf cohomology''. It is justified by the following theorem and by the cup product and duality proved for these spaces.

Translation by time $x$ preserves rank and multiplies degrees by $\ee^x$, hence multiplies heights, and squared norms in $\cH$, by $\ee^x$. So pullback $\phi_x^*$ satisfies
\begin{equation}\label{eq:unitary}
 \|\phi_x^*h\|^2=\ee^x\|h\|^2,\qquad \ee^{-x/2}\phi_x^*=\ee^{\ii xD}\quad\text{with } D \text{ self-adjoint}.
\end{equation}
An eigenvector of $D$ with eigenvalue $t$ corresponds to the point $\frac12+\ii t$. The first identity is the analogue of the fact that Frobenius multiplies the cup product on $H^1$ of a curve by $q$.

\begin{theorem}[{\cite[Thm.~1.1]{ATC-II}, for one marked level}]\label{thm:harmonic}
Fix an admissible price and a curve with the markings of \cite[Thm.~8.8]{ATC-I}, and let $m_\rho(t)$ be the multiplicities of \cref{thm:degree} for a marked level with group $G$. On the vectors of $\cH$ fixed by $\ker(K\to G)$, the right action of $\R\times G$ by pullback is the Hilbert sum of the representations $(x,g)\mapsto \ee^{(\frac12+\ii t)x}\rho(g)^{-1}$, each with multiplicity exactly $m_\rho(t)$.
\end{theorem}

The upper bound for the multiplicities comes from an inequality $\|A(P)\|_{\mathrm{HS}}^2\le2E(P)$ for the operators $A(P)$ obtained by averaging pullbacks over a profile \cite[Thm.~4.1, (4.3)]{ATC-II} (stated there as $\le4E(P)$ for the norm over $\R$); it also shows that the spectrum is discrete. The lower bound, that sufficiently many independent families exist, is the longest part of Paper~II \cite[\S\S5--18]{ATC-II}, and we have not followed its proof.

For a coefficient $V$ the harmonic one-forms with values in $V$ are $H^1_F(V)=(\cH\otimes V)^{K_F}$, and there are similar spaces $H^0_F(V)$, $H_F^2(V)$ with $\cH$ replaced by lines on which $\phi^*_x$ acts as $1$ and $\ee^x$. Write $H_F^j(V)_s$ for the subspace on which pullback by time $x$, with inverse transport in $V$, is $\ee^{sx}$.

\subsection{The divisor theorem}\label{subsec:divisor}

\begin{theorem}[{\cite[Thm.~1.1]{ATC-IV}}]\label{thm:divisor}
Fix an admissible price and a curve with the markings of \cite[Thm.~1.1]{ATC-III}. Let $V$ be any finite-dimensional continuous unitary representation of $Z_F=\R\times K_F$. Then $\Lambda(V,s)$ continues meromorphically to $\C$, satisfies $\Lambda(V,s)=\epsilon(V)\Lambda(V^\vee,1-s)$ with $|\epsilon(V)|=1$, and
\begin{equation}\label{eq:divisor}
 \ord_s\Lambda(V,\cdot)=\dim H_F^1(V^\vee)_s-\dim H_F^0(V^\vee)_s-\dim H_F^2(V^\vee)_s .
\end{equation}
All its zeros have real part $\frac12$. Its poles lie at $\ii u$ and $1+\ii u$, one pair for each copy in $V$ of the character $(x,k)\mapsto \ee^{\ii ux}$.
\end{theorem}

The dual $V^\vee$ comes from the conventions for Frobenius and pullback. The location of the zeros is that of \cref{thm:degree}: twists by $\ee^{\ii ux}$ shift $s$, and if time acts trivially, $V$ factors through a compact Lie group and is turned by induction from $Z_F$ to $Z$ into a representation of a marked level.

The proof compares local and global expressions for one distribution in time. At positive times, the trace of the flow on forms is a sum over returns: this is the explicit formula on a marked level \cite[Thm.~13.4]{ATC-I}, pushed to $\cC_F$ by induction, with local terms computed from the stabilizers \cite[Thm.~2.3]{ATC-IV}. At time zero one reads the conductor. A Mellin transform turns the trace into regularized determinants, and $\Lambda(V,s)$ becomes, up to explicit constants, the alternating product of $\det_\zeta\bigl((s-\Theta_j)/2\pi\bigr)$, $\Theta_j$ being the generator of the flow in degree $j$ \cite[Thm.~3.2]{ATC-IV}. This is the form proposed by Deninger \cite{Deninger1998}. The divisor can be read from this product because the exponents in degrees $0,1,2$ have real parts $0,\frac12,1$ and cannot cancel.

For $V$ trivial on $F=\Q$, \eqref{eq:divisor} says that $\dim\ker(D-t)$ on $\cH^K$ is the order of $\zeta$ at $\frac12+\ii t$, and that $H^0$ and $H^2$ account for the poles of $\Lambda$ at $0$ and $1$. For a unitary Hecke character $\chi$ one takes for $V$ the pullback of $\bar\chi$ along $Z_F\to W_F\to\A_F^\times/F^\times$. Here Paper~II gives a more direct argument for the location of the zeros. The prime returns on the curve agree with the values of $\chi$ up to an error so small that the difference of the classical explicit formula and that of the curve is a tempered distribution. The classical formula is then itself tempered, so that $\Lambda_F(\cdot,\chi)$ has no zero to the right of the line, and its functional equation excludes zeros to the left. Comparing long averages at each frequency identifies the multiplicities \cite[Thms.~24.1 and~25.3]{ATC-II}.

\subsection{Location of the zeros and their spectral realization}\label{subsec:selfadjoint}
The result of \cref{subsec:hilbert,subsec:divisor} can be summarized by saying that the zeros are the eigenvalues of $\frac12+\ii D$ (for general $V$, of the corresponding operator on $H^1_F(V^\vee)$) and that $D$ is self-adjoint. The proof consists of several statements with different inputs. \Cref{fig:logic} shows how they depend on each other, and \cref{tab:depend} lists the inputs.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,
 b/.style={rectangle,rounded corners=2pt,draw=ink!60,fill=white,align=center,inner sep=3pt,text width=3.05cm,minimum height=1.1cm},
 inp/.style={b,draw=rust,densely dashed,fill=rust!7},
 res/.style={b,draw=ink,line width=1pt}]
 \fill[tealblue!8,rounded corners=6pt] (-1.85,0.85) rectangle (1.85,-5.25);
 \fill[ink!6,rounded corners=6pt] (2.35,-5.45) rectangle (6.05,-7.35);
 \node[font=\footnotesize\bfseries,tealblue!80!black,anchor=south] at (0,0.88) {location};
 \node[font=\footnotesize\bfseries,ink!80,anchor=west] at (6.2,-6.4) {spectral realization};
 \node[b] (price) at (0,0) {admissible price\\ \cref{def:admissible}};
 \node[b] (sys) at (0,-2.1) {bundles, degrees,\\ sections, markings\\ \cref{subsec:systems,subsec:sections,subsec:motions}};
 \node[b] (deg) at (0,-4.35) {degree formula:\\ real $t$, integral $m_\rho(t)$\\ \cref{thm:degree}};
 \node[b] (curve) at (4.2,-2.1) {positions, curve $\cC_F$,\\ stabilizers $L_v$\\ \cref{thm:curve}};
 \node[b] (div) at (4.2,-4.35) {divisor of $\Lambda(V,s)$,\\ every unitary $V$\\ \cref{thm:divisor}};
 \node[b] (hilb) at (4.2,-6.4) {harmonic forms:\\ $m_\rho(t)$ is a dimension\\ \cref{thm:harmonic}};
 \node[inp] (erh) at (-4.4,-3.2) {\emph{input}: ERH for $\zeta_F$,\\ Artin holomorphy};
 \node[inp] (pi) at (8.4,0) {\emph{input}: cuspidal $\pi$,\\ Rankin--Selberg};
 \node[b] (vpi) at (8.4,-2.1) {unitary\\ coefficient $V_\pi$\\ \cref{thm:vpi}};
 \node[res] (grh) at (8.4,-4.35) {grand RH;\\ Ramanujan};
 \draw[cons] (price)--(sys); \draw[cons] (sys)--(deg); \draw[cons] (sys)--(curve);
 \draw[cons] (erh.east)--(sys.west); \draw[cons] (erh.east)--(deg.west);
 \draw[cons] (deg)--(div); \draw[cons] (curve)--(div);
 \draw[cons] (deg.south) |- (hilb.west); \draw[cons] (hilb)--(div);
 \draw[cons] (pi)--(vpi); \draw[cons] (curve)--(vpi); \draw[cons] (div)--(grh); \draw[cons] (vpi)--(grh);
 \draw[cons,densely dashed] (div.north east)--node[above,sloped,font=\scriptsize]{Step 5}(vpi.south west);
\end{tikzpicture}
\caption{What is deduced from what. The zeros are placed on the line in the shaded column on the left. Harmonic forms, below, give the multiplicities a meaning as dimensions; they enter \cref{thm:divisor} in this way and not in the location. Dashed boxes are theorems from outside the series. The dashed arrow: \cref{thm:divisor} is used to show $\Lambda(V_\pi,s)=\Lambda_\pi(s)$, after $V_\pi$ has been constructed.}\label{fig:logic}
\end{figure}

\begin{table}[ht]
\caption{What is proved from what. ERH denotes the Riemann hypothesis for all $\zeta_F$ \cite{OAI-ERH}, AH the holomorphy of Artin $L$-functions \cite{OAI-ARTIN}. ERH is used already in the construction of the arithmetic system \cite[\S6.3]{ATC-I}, hence indirectly everywhere; AH enters through the levels with finite Galois group. The last column lists direct uses in the proof of the statement.}\label{tab:depend}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{4.5cm}@{}}
\toprule
Statement & Source of the proof & Direct use of ERH, AH\\
\midrule
(a) the prime sums of a marked level have a spectral measure on the real line, so that only real frequencies $t$ occur & nonnegative energy and the two signs in \eqref{eq:twosign} \cite[Lemma~12.3]{ATC-I} & RH for $\zeta$, for the scalar term; for finite Galois groups ERH gives the location directly \cite[Lemma~8.10]{ATC-I}\\
(b) $m_\rho(t)\ge0$ & nonnegative atoms in the limit of energies \cite[\S12]{ATC-I} & for finite Galois groups, AH \cite[Lemma~8.10]{ATC-I}\\
(c) $m_\rho(t)\in\Z$ & ranks of section spaces on powers \cite[Thm.~14.1]{ATC-I} & none found by us\\
(d) the space $\cH$ and its metric & heights of elliptic families \cite[\S3]{ATC-II} & none found by us\\
(e) $D$ is self-adjoint & translation multiplies heights by $\ee^x$, \eqref{eq:unitary} & none found by us\\
(f) spectrum of $D$ $=$ the $t$ with $m_\rho(t)>0$ & trace inequality, and construction of independent families \cite[\S\S4--18]{ATC-II} & none found by us\\
(g) $m_\rho(t)$ $=$ order of a zero; completed function & explicit formula on the level \cite[Thms.~13.4 and~15.1]{ATC-I}; for $\Lambda(V,s)$ local terms from stabilizers \cite[Thms.~2.3 and~3.2]{ATC-IV} & through comparison with finite Galois levels\\
(h) $\Lambda(V_\pi,s)=\Lambda_\pi(s)$ & \cref{subsec:cuspidal} & through \cref{thm:divisor}\\
\bottomrule
\end{tabularx}
\end{table}

\emph{In the order of the proof, self-adjointness does not locate the zeros.} The location comes from (a), by way of the explicit formula in (g), and $\cH$ does not occur in either. \Cref{thm:harmonic} is the comparison (f) of eigenspaces with the numbers $m_\rho(t)$, which are already attached to real $t$; it is (g) that connects these numbers with zeros. For Hecke characters the authors say that the divisor is found ``independently of the forms'' \cite[p.~3]{ATC-II}.

\emph{It is a second reason for the same fact.} Once every zero is known to be an exponent of the flow in degree one, \eqref{eq:unitary} alone gives $\Re s=\frac12$; this is how Paper~I introduces the forms \cite[p.~7]{ATC-I}. As in \cref{subsec:whycurve}, the difficulty is to show that every zero occurs, and in the source this is done by way of (a) and (g). We do not claim that no other order of the argument is possible.

\emph{What is new in rank one.} ERH and AH are theorems of earlier preprints of the same group; for the first see \cite{Eto-ERH}. In the citations we have followed they do not rest on the curve. We have not audited all dependencies, and therefore make no stronger statement about circularity. In any case the curve does not give a new proof of ERH. For a character of finite order the critical line follows from ERH alone, by class field theory. What the series adds in rank one is the critical line for Hecke characters of infinite order, including nonalgebraic ones (for algebraic ones Paper~II refers to related earlier theorems), and the realization of all zeros, with multiplicity, in eigenspaces.

In Weil's proof the sign comes from one inequality for intersection numbers on a surface. Here there are two sources of positivity. Ranks of section spaces, also on powers of the curve, and the energy obtained from their degrees are nonnegative; this gives the location and the integrality. Heights of synthetic points are nonnegative; this gives the metric on forms.

\subsection{From a cuspidal representation to a coefficient}\label{subsec:cuspidal}
\Cref{thm:divisor} concerns functions built from representations of $Z_F$. The link with $\pi$ is a theorem of Paper~VII \cite{ATC-VII}. Recall that $z_v$ is a first return at $v$.

\begin{theorem}[{\cite[Thm.~1.3]{ATC-VII}, abridged}]\label{thm:vpi}
For each admissible price one can choose a marked curve such that for all $F,n$ and all unitary cuspidal $\pi$ of $\GL_n(\A_F)$ there is an irreducible unitary coefficient $V_\pi$ of dimension $n$, unique up to isomorphism, with $V_\pi(z_v)\in A_v$ for almost every finite~$v$. This then holds at every finite $v$ where $\pi_v$ is unramified. At every finite place the Euler polynomial and the conductor exponent of $V_\pi$ are those of $\pi_v$, at every infinite place $V_\pi^\vee|_{W_{F_v}}$ is the Langlands parameter of $\pi_v$, and $\Lambda(V_\pi,\cdot)=\Lambda_\pi$.
\end{theorem}

With \cref{thm:divisor} this gives the two main theorems: the \emph{grand Riemann hypothesis}, in the form
\begin{equation}\label{eq:grh}
 \ord_{s=\frac12+\ii t}\Lambda_\pi(s)=\dim H_F^1(V_\pi^\vee)_{\frac12+\ii t},\qquad\text{and no other zeros}
\end{equation}
\cite[Thm.~1.1]{ATC-VII}, and, since the eigenvalues of a unitary operator $V_\pi(z_v)$ have absolute value one, the Ramanujan conjecture at the unramified places. (Temperedness at all places is \cite[Thm.~1.2]{ATC-VII}.) Over function fields the analogue of \cref{thm:vpi} is the theorem of Drinfeld and L.~Lafforgue, where $V_\pi$ is an $\ell$-adic sheaf found in the cohomology of moduli of shtukas. The source proceeds in five steps.

\emph{Step 1: a function instead of a representation.} Suppose $V$ of dimension $n$ were known, and let $c$ be a volume form on it. For $B\in\operatorname{End}(V)$ acting in the $i$th argument of $c$, write $B^{(i)}c$. Then
\begin{equation}\label{eq:volume}
 \sum_{i=1}^nB^{(i)}c=\tr(B)\,c,\qquad \prod_{i=1}^n(1+uB^{(i)})\,c=\det(1+uB)\,c .
\end{equation}
For $n=2$ the first identity is $\det(Bx,y)+\det(x,By)=\tr B\cdot\det(x,y)$. So the function $m(g_1,\dots,g_n)$ on $Z_F^n$ given by the determinant of the matrix whose $i$th row is the $i$th row of $V(g_i)$ satisfies, with $R_i(z)$ denoting right translation by $z$ in the $i$th argument,
\begin{equation}\label{eq:heckeeq}
 \sum_{i=1}^nR_i(z_v)\,m=\tr(A_v)\,m,\qquad\prod_{i=1}^n\bigl(1+uR_i(z_v)\bigr)m=\det(1+uA_v)\,m .
\end{equation}
These equations make sense without $V$, since $A_v$ is given by $\pi$. The main theorem of the longest part of Paper~VII says that they have a nonzero continuous solution: one $m$ which satisfies the first equation at all conjugates of $z_v$ for almost all places of residue degree one, and the second at one unramified place \cite[Thm.~2.1]{ATC-VII}. (Here $n\ge2$ and $\pi$ is normalized by a twist $|\det|^{\ii u}$; for $n=1$ one uses class field theory.)

\emph{Step 2: constructing $m$.} A cusp form $f\neq0$ in $\pi$ is a function on a space of lattices. Changing a lattice at a prime one line at a time corresponds to moving a position on the curve, and the values of $f$ are used as coefficients of a cycle of such lattice modifications. Its normalized self-intersection tends to $\|f\|^2>0$ \cite[Cor.~13.5]{ATC-VII}. This guarantees that some section has a nonzero value \cite[Thm.~14.2]{ATC-VII}. Its values, as the $n$ positions are moved independently, give $m$. Moving one of them through a full period applies a Hecke operator; $f$ is an eigenfunction with eigenvalue given by $\tr A_v$, and \eqref{eq:heckeeq} follows \cite[Prop.~45.1]{ATC-VII}. That the \emph{same} section works for all primes requires the two companion papers \cite{ATC-VIIA,ATC-VIIB}. This step, some 170 pages of Paper~VII and the 976 pages of its companions, is a black box for us. According to \cite[p.~6]{ATC-VII} it takes as input neither a critical-line theorem in higher rank nor a converse theorem.

\emph{Step 3: recovering $V_\pi$.} Decompose $m$ under $K_F^n$. The equations force each component to be a combination of terms $\ee^{b\cdot x}p(x)$ with $p$ polynomial. Take one such term, let $c$ be a nonzero coefficient of the highest homogeneous part of $p$, and put $\tau_i(x,k)=\ee^{b_ix}\rho_i(k)$, where $\rho_i$ is the representation of $K_F$ in the $i$th argument. Then $\sum_i\tau_i(z_v)^{(i)}c=\tr(A_v)c$. Let a type $\tau$ of dimension $d$ occur $n_\tau$ times among the $\tau_i$. Equidistribution of the returns allows one to replace $\tau_i(z_v)$ by any $B\in\operatorname{End}(\tau)$ when $\tau_i=\tau$, and by $0$ for the other types, and gives $\sum_{\tau_i=\tau}B^{(i)}c=r_\tau\tr(B)c$ for a constant $r_\tau$. The choice $B=1$ gives $n_\tau=r_\tau d$, and a projection of rank one, for which the left side has integral eigenvalues, shows that $r_\tau$ is an integer. So $V_\pi=\bigoplus\tau^{r_\tau}$ has dimension $\sum_\tau n_\tau=n$ and the right traces \cite[Lemma~3.4, Thm.~3.1]{ATC-VII}.

\emph{Step 4: unitarity and irreducibility.} A priori time may act on $V_\pi$ by nonunitary characters. The Dirichlet series of $\log L(s,\pi\times\pi^\vee)$ has nonnegative coefficients and converges for $\Re s>1$, by Rankin--Selberg theory \cite{JacquetShalika1981}. Together with the determinant of $V_\pi$ at one element this forces unitarity, and the simple pole at $s=1$ forces irreducibility \cite[Thm.~5.1]{ATC-VII}.

\emph{Step 5: the $L$-functions agree.} So far traces are matched only at almost all places of degree one. Here \cref{thm:divisor} is used for the first time. Applied to $V_\pi\otimes V_\pi^\vee$, it excludes poles and zeros of its Euler product in $\Re s>\frac12$ except at $1$. From this one deduces that $|\log_{q_v}|\alpha||\le\frac14$ for the eigenvalues $\alpha$ of $A_v$ and that the unmatched traces are small in mean square; hence the quotient of the two Euler products is holomorphic and nonzero for $\Re s>\frac12$. Then $\Lambda_\pi$ has no zeros there because $\Lambda(V_\pi,\cdot)$ has none, and by the functional equation none with $\Re s<\frac12$. The exact equality $\Lambda_\pi=\Lambda(V_\pi,\cdot)$ and the matching at individual places follow \cite[Cor.~5.3, Thms.~6.1 and~7.1]{ATC-VII}.

Ramanujan for $\pi$ is not used to prove \eqref{eq:grh}. At ramified places temperedness needs an additional argument, which uses the coefficients of cuspidal representations of rank at most $n/2$ \cite[\S10]{ATC-VII}. No algebraicity of $\pi$ is assumed, so that Maass forms are included. With the coefficient $V_\pi\otimes V_\sigma$ the corresponding statement follows for Rankin--Selberg $L$-functions $\Lambda_{\pi\times\sigma}$, which may have poles \cite[Thm.~11.1]{ATC-VII}; here the temperedness just proved is used to compare the finite Euler factors. That every irreducible unitary coefficient arises from some $\pi$, and the compatibility with the local Langlands correspondence at ramified places, are proved in \cite{ATC-VIII}.
\section{Comparison with the repository \texorpdfstring{\lean{gln}}{gln}}\label{sec:gln}

The anonymous GitHub repository \lean{gln} \cite{GLN}, in a commit of December 29, 2026, is a Lean library whose exported theorems include the grand Riemann hypothesis and the Ramanujan conjecture for $\GL_n$ over number fields. Its argument also starts from a lower bound for tensors. Is it the same proof in another language? We compare the two arguments at the points where they meet. We have read definitions and theorem statements in the Lean source, not the proofs as a whole. A reading guide \cite{GLN-GUIDE}, written by AI systems at the request of M.~O. Rubinstein, helped us to find the relevant files; where a statement rests on the guide alone, we say so.

\subsection{Formal statements and verification status}\label{subsec:glnstatus}
Both developments state the hypothesis for the unitary cuspidal representations $\pi$ of $\GL_n$ over number fields, and for Rankin--Selberg products. OpenAI's theorem \cite{OAI-GRH-LEAN} concerns the Euler product over the places outside a finite set, continued meromorphically to $\C$: its zeros with $\Re s>0$ have real part $\frac12$. Since the omitted factors have no zeros, this and the functional equation of \cref{subsec:statement} give the location of all zeros of $\Lambda_\pi$. The final theorem of \lean{gln} (\lean{riemann\_hypothesis\_standard\_and\_pairs}) concerns completed functions, includes sums of cuspidal representations, and is formulated through a local Langlands correspondence. Neither theorem interprets the order of a zero, as \eqref{eq:grh} does.

According to the record of Sutherland \cite{Sutherland-GLN}, consulted on January 1, 2027, the proofs of \lean{gln} are accepted by Lean and use only its three standard axioms. For OpenAI's proof of the grand Riemann hypothesis we know of no independent check; we have type-checked the statement, but not the proof. A machine check shows that a formal statement has been proved, not that it says what its name suggests. The definitions in OpenAI's statement agree, as far as we can see by reading them, with those of \cref{subsec:statement}. The much longer definitions of \lean{gln}, which include an encoding of local Langlands parameters, we have not audited.

\subsection{The initial lower bound}\label{subsec:glnbegin}
Let $N=2^k$ and let $X_N$ be the tensor with four indices $x_0,\dots,x_3\in\{1,\dots,N\}$ which is $1$ if $x_0=x_2$ and $x_1=x_3$, and $0$ otherwise. If the indices sit at the corners of a square, in cyclic order, it consists of two wires along the diagonals. The library compares it with networks that carry little along the diagonals. A network consists of four $0$--$1$ tensors, one at each corner, joined by six internal indices, one for each side and each diagonal, which are summed over. For $\delta>0$ call the resulting tensor \emph{$\delta$-thin} if for some $\theta\in[0,1]$ the internal indices take at most
\[
 N^{\theta+\delta},\;N^{1-\theta+\delta},\;N^{\theta+\delta},\;N^{1-\theta+\delta}\ \text{ values on the four sides,}\qquad N^{\delta}\ \text{ values on each diagonal.}
\]

\begin{theorem}[{\lean{Seed.claim} in \cite{GLN}}]\label{thm:seed}
There are $\delta>0$ and $C\in\R$ such that for infinitely many $k$ the following holds. Let $\mathcal F$ be any set of at most $N^\delta$ tensors which are $\delta$-thin, and consider the integral tensors whose entries differ by at most $N^{-C}$ from those of some element of the real span of $\mathcal F$. Then $X_N$ is not a linear combination of these tensors with rational coefficients.
\end{theorem}

This is a statement about one sequence of tensors. It is not a bound for the approximation of arbitrary tensors, and approximation enters only through the integral tensors near the span. Duality converts it into cost functions on tensors for which crossing pairs cost strictly more than planar ones. There is one cost for each absolute value of the field, and the product formula ties them together.

A weaker form of \cref{thm:seed} follows from the existence of a Euclidean price. Put the four indices at the corners of a square of side $1$ and let $w$ be its mean width. By additivity $H(X_N)=2\sqrt2\,\log N$. A $\delta$-thin tensor is a restriction of the product of its six wires, so its price is at most $(2+(4+2\sqrt2)\delta)\log N$. By \eqref{eq:softmax} a linear combination of at most $N^\delta$ such tensors costs at most $w\,\delta\log N$ more. Hence, if $\delta$ is small, $X_N$ is not in the linear span of $\mathcal F$ (\cref{fig:crossing}). This argument uses no arithmetic and does not cover the approximation in \cref{thm:seed}. In the ATC series arithmetic enters through \cref{def:admissible} instead. We do not know whether \cref{thm:seed} can be deduced from the existence of an admissible price, or conversely. 

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
 \begin{scope}
  \draw[ink!25,dashed] (0,0) rectangle (2.2,2.2);
  \draw[rust,line width=2.6pt] (0,0)--(2.2,2.2);
  \draw[white,line width=5pt] (0.9,1.3)--(1.3,0.9); \draw[rust,line width=2.6pt] (0,2.2)--(2.2,0);
  \foreach \x/\y/\n/\q in {0/0/3/below left,2.2/0/2/below right,2.2/2.2/1/above right,0/2.2/0/above left}{\fill[ink] (\x,\y) circle(2pt) node[\q]{$x_{\n}$};}
  \node[nt] at (1.1,-0.95) {the crossing tensor $X_N$};
 \end{scope}
 \begin{scope}[xshift=4.5cm]
  \draw[tealblue,line width=3pt] (0,2.2)--(2.2,2.2) (0,0)--(2.2,0);
  \draw[tealblue,line width=1.5pt] (0,0)--(0,2.2) (2.2,0)--(2.2,2.2);
  \draw[tealblue,line width=.35pt] (0,0)--(2.2,2.2) (0,2.2)--(2.2,0);
  \foreach \x/\y/\n/\q in {0/0/3/below left,2.2/0/2/below right,2.2/2.2/1/above right,0/2.2/0/above left}{\fill[ink] (\x,\y) circle(2pt) node[\q]{$x_{\n}$};}
  \node[above] at (1.1,2.25) {$N^{\theta+\delta}$}; \node[left] at (0,1.1) {$N^{1-\theta+\delta}$};
  \node[fill=white,inner sep=1.5pt] at (1.1,1.1) {$N^\delta$};
  \node[nt] at (1.1,-0.95) {a $\delta$-thin network};
 \end{scope}
 \begin{scope}[shift={(8.5,0)},x=2.05cm]
  \node[anchor=west] at (0,2.5) {Euclidean price, in units of $\log N$};
  \fill[rust!35] (0,1.5) rectangle (2.828,1.95); \draw[rust] (0,1.5) rectangle (2.828,1.95);
  \node at (1.41,1.725) {two diagonals: $2\sqrt2$};
  \fill[tealblue!25] (0,0.65) rectangle (2,1.1); \draw[tealblue] (0,0.65) rectangle (2,1.1);
  \draw[tealblue,densely dashed] (2,0.65) rectangle (2.441,1.1);
  \node at (1,0.875) {sides: $\le2$}; \node at (2.22,0.875) {$O(\delta)$};
  \draw[ink!60] (0,0.25)--(3,0.25);
  \foreach \x in {0,1,2,3}{\draw[ink!60] (\x,0.3)--(\x,0.2) node[below]{$\x$};}
  \node[nt] at (1.5,-0.95) {for small $\delta$ a gap remains,\\ also for sums of $N^\delta$ networks};
 \end{scope}
\end{tikzpicture}
\caption{Why crossing wires are not a short sum of thin networks. The indices sit at the corners of a unit square. The line widths suggest how many values are carried, here for $\theta$ near $\frac23$. The upper bar is the price of $X_N$. The lower one is an upper bound for the price of the networks: whatever $\theta$ is, the four sides contribute at most $2+4\delta$. The dashed part collects all terms with $\delta$, namely $4\delta$ for the sides, $2\sqrt2\,\delta$ for the diagonals and $w\delta$, $w=2$, for the summation; it is drawn for $\delta=0.05$. \Cref{thm:seed} asserts much more, since it also allows approximation.}\label{fig:crossing}
\end{figure}

The costs of \lean{gln} differ from a Euclidean price in that they are not prescribed on matrices by a length function. From the costs, as from the price, one constructs objects with a real-valued rank and a degree, and a group which is an extension of $\R$ by a compact group, in which a prime $p$ sits at time $\log p$. We have found no analogue of the positions and the quotient stack of \cref{subsec:stack} in the library; what its authors call a curve is a system of subobjects with rank, degree and flow. Since the proof of \cref{thm:degree} does not use positions either, the comparison is best made with the upper half of \cref{tab:roles}. We do not claim that the two systems are equivalent.

\subsection{Two uses of positivity}\label{subsec:glnpos}
\emph{Rank one.} For a Hecke character, \lean{gln} bounds from above the number of crossings of two sections by the product of their degrees. This gives an estimate for weighted sums over primes, of the form
\[
 \sum_v(\log q_v)\,f(v)\ \le\ (\text{main term})+C\,X^{1/2},\qquad f\ge0,
\]
at scale $X$. Nothing is said about a lower bound. The difference of the two sides is a nonnegative function of $\log X$, and its Laplace transform has poles at the zeros of the $L$-functions to the right of the line. By Landau's lemma the transform of a nonnegative function has a singularity at the \emph{real} point of its abscissa of convergence. So a complex zero with $\Re s>\frac12$ would require a real one, and real zeros are excluded by separate arguments. In the terms of \cref{subsec:ff} this is Stepanov's method with Landau's lemma in the place of the passage to all extensions $\F_{q^m}$. We have found no Riemann hypothesis among its inputs, in contrast with \cref{tab:depend}.

\emph{Higher rank.} Here the library proves the Ramanujan conjecture at the unramified places first, and uses it (\lean{IsForm.tempered}). According to the guide \cite{GLN-GUIDE}, on which we rely for this point, it is obtained for $n\ge3$ from intersection numbers and the Kuznetsov formula, and for $n=2$ from a Riemann hypothesis for representations of a cover group, by deleting an Euler factor. Let $r$ be the degree of $\pi$, as a representation of $\GL_r$. A \emph{numerical shtuka} is a table of intersection numbers: a linear functional $\mathrm{num}$ on the degree $2r$ part of a ring modelled on the intersection ring of toric varieties. It is nonnegative on products of classes which play the part of effective and nef divisors, transforms by a power of $|\det h|$ under $h$ in the linear group, and satisfies a sign condition which for primitive classes $\xi$ of middle degree reads
\begin{equation}\label{eq:sign}
 (-1)^r\,\mathrm{num}(\xi^2)\ \ge\ 0 .
\end{equation}
This is the Hodge--Riemann sign; for $r=1$ it is the Hodge index inequality $D^2\le2ab$ of \cref{subsec:ff}, for classes with $a=b=0$. The library gives no variety of which these would be the intersection numbers. A zero of $L(s,\pi)$ with $\Re s>\frac12$ would produce (we do not explain how) two classes $\xi,\xi'$ with
\[
 \mathrm{num}(\xi\,\xi^*)=0,\qquad\mathrm{num}(\xi\cdot R\xi')\ne0,
\]
where $*$ is a conjugation and $R$ a reflection. If the pairing $(x,y)\mapsto\mathrm{num}(xy^*)$ were semidefinite on all classes concerned, the Cauchy--Schwarz inequality would make the null vector $\xi$ orthogonal to everything, a contradiction. The sign condition gives this only up to a term which measures the failure of primitivity, and the main work is to show that this term does not matter for $\xi$ and $\xi'$. Hence there is no such zero (\lean{not\_isPair}, \lean{isEmpty\_zero}). As far as we can see, no object like $V_\pi$ enters this step, although the library has such objects: by \lean{cusp\_forms\_are\_covers}, every cuspidal eigenform for $\GL_n$ has an irreducible unitary representation of dimension $n$ whose Frobenius eigenvalues are, at almost all places, the eigenvalues of $A_v$. Completed functions and pairs come later, by transfer through a group of Langlands type.

\subsection{The spectral space}\label{subsec:glnspectral}
The library also contains a Hilbert space (\lean{PointsAreZeros}, \lean{ZerosArePoints}). It is spanned by classes of points of the curve $y^2=x^3-x$ with values in a system as above. The inner product is given by the canonical height, multiplication by $\ii$ comes from the complex multiplication, and the group of motions acts by unitary operators times $\ee^{x/2}$. This is the description of $\cH$ in \cref{subsec:hilbert}; there is also a conjugate-linear operator $J$ of norm at most one which commutes with the motions. The theorem states that the space is a discrete sum, in which each multiplicity is \emph{at most} the order of the corresponding $L$-function at the corresponding point of the line. Equality, and the statement that $J$ is antiunitary with $J^2=-1$ on the whole space, are proved under a hypothesis on the system called \lean{Hard}; the library shows that there is a system satisfying it. \Cref{thm:harmonic} asserts more: equality for the curve of every admissible price.

In the library the Riemann hypothesis is proved without this theorem. In both developments, then, the zeros are placed on the line by positivity statements about ranks, degrees or intersection numbers, and the spectral statement is separate; in the OpenAI series this refers to nontrivial coefficients, the case of $\zeta_F$ being an input. \Cref{tab:compare} collects the differences.

\begin{table}[ht]
\caption{Where the two proofs differ.}\label{tab:compare}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
& OpenAI, ATC series & \lean{gln}\\
\midrule
Hecke $L$-functions & known zeros of $\zeta_F$, degree formula, boundedness of twisted prime sums & one-sided prime bound and Landau's lemma; we found no known case among the inputs\\
Cuspidal $\pi$, $n\ge2$ & coefficient $V_\pi$; its $L$-function is $\Lambda_\pi$ & a zero contradicts the sign \eqref{eq:sign}\\
Ramanujan & parallel consequence of the unitarity of $V_\pi$ & proved before (for $n=2$ from a Riemann hypothesis on covers), and used\\
Order of a zero & dimension of a space of harmonic forms & upper bound for a multiplicity; equality for systems satisfying \lean{Hard}, which exist\\
\bottomrule
\end{tabularx}
\end{table}
\section{How much depends on the price?}\label{sec:choice}

The smooth projective curve of a function field over $\F_q$ is determined by the field. The curve $\cC_F$ is determined by $F$, an admissible price and auxiliary choices of markings. Is the price a mere tool, or does the curve remember it?

For the theorems about zeros the question does not matter. The grand Riemann hypothesis and the Ramanujan conjecture do not mention a price, and one admissible price is enough to prove them. Such a price exists \cite[Thm.~2.2]{ATC-I}, and its extension to $\Qbar$ is unique up to $\Gal(\Qbar/\Q)$ (\cref{thm:height}); the sources do not claim that the price itself is unique. For two prices one can compare the objects constructed from them, and the answer depends on the object (\cref{fig:choice}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
 \draw[tealblue,line width=2pt] (0,0.5)--(0,-6.19); \draw[rust,line width=2pt] (7.6,0.5)--(7.6,-6.19);
 \node[above,align=center] at (0,0.5) {price $H$}; \node[above,align=center] at (7.6,0.5) {price $H'$};
 \draw[ink,line width=.9pt,double,double distance=1.4pt] (0.06,-0.00)--(7.54,-0.00);
 \node[above=1.5pt] at (3.8,-0.00) {prices of matrices}; \node[anchor=west] at (7.95,-0.00) {\eqref{eq:twosite}};
 \draw[ink!60,line width=.7pt,densely dashed] (0.06,-0.82)--(3.45,-0.82) (4.15,-0.82)--(7.54,-0.82); \node at (3.8,-0.82) {?};
 \node[above=1.5pt] at (3.8,-0.82) {prices of tensors with three or more indices}; \node[anchor=west] at (7.95,-0.82) {uniqueness not claimed \cite{OAI-EUC,ATC-I}};
 \draw[ink!60,line width=.7pt,densely dashed] (0.06,-1.64)--(3.45,-1.64) (4.15,-1.64)--(7.54,-1.64); \node at (3.8,-1.64) {?};
 \node[above=1.5pt] at (3.8,-1.64) {curve with flow, sections and degrees}; \node[anchor=west] at (7.95,-1.64) {``not clear'' \cite[\S7.2]{ATC-Guide}};
 \draw[ink,line width=.9pt,double,double distance=1.4pt] (0.06,-2.46)--(7.54,-2.46);
 \node[above=1.5pt] at (3.8,-2.46) {group $Z_F$ over $W_F$, labels by cuspidal $\pi$}; \node[anchor=west] at (7.95,-2.46) {\cite[Thm.~1.1]{ATC-X}, see \cite[\S7.2]{ATC-Guide}};
 \draw[ink!60,line width=.7pt,densely dashed] (0.06,-3.28)--(3.45,-3.28) (4.15,-3.28)--(7.54,-3.28); \node at (3.8,-3.28) {?};
 \node[above=1.5pt] at (3.8,-3.28) {local maps $W_{F_v}\times\SU(2)\to Z_F$, $v$ finite}; \node[anchor=west] at (7.95,-3.28) {open in general \cite[\S7.2]{ATC-Guide}};
 \draw[ink,line width=.9pt,double,double distance=1.4pt] (0.06,-4.10)--(7.54,-4.10);
 \node[above=1.5pt] at (3.8,-4.10) {frequencies and multiplicities of $V_\pi$}; \node[anchor=west] at (7.95,-4.10) {\cref{thm:divisor,thm:vpi}};
 \draw[ink,line width=.9pt,double,double distance=1.4pt] (0.06,-4.92)--(7.54,-4.92);
 \node[above=1.5pt] at (3.8,-4.92) {periods and Galois actions, geometric origin}; \node[anchor=west] at (7.95,-4.92) {\cite[Prop.~149.1]{ATC-XXIX}};
 \draw[ink!60,line width=.7pt,densely dashed] (0.06,-5.74)--(3.45,-5.74) (4.15,-5.74)--(7.54,-5.74); \node at (3.8,-5.74) {?};
 \node[above=1.5pt] at (3.8,-5.74) {periods and Galois actions, all systems}; \node[anchor=west] at (7.95,-5.74) {open \cite[p.~840]{ATC-XXIX}};
\end{tikzpicture}
\caption{Two admissible prices $H$, $H'$ and the objects built from them. Double line: the sources state agreement (for $Z_F$, an isomorphism for suitably marked curves). Dashed line: agreement is neither proved nor refuted in the sources we have read. No two different admissible prices are exhibited either.}\label{fig:choice}
\end{figure}

The frequencies and multiplicities of $V_\pi$ agree for a simple reason: they are the orders of zeros of $\Lambda_\pi$, which does not depend on the price. This does not make the curves equivalent. The spaces $\cH^{K_F}$ and $\cH'^{K_F}$ for two prices are isomorphic as unitary representations of $\R$ because they have the same multiplicities, but the isomorphism need not come from a map of curves. For the curves themselves the guide says: ``It is not clear whether different prices give equivalent curves with their flows, arithmetic sections and degrees'' \cite[\S7.2]{ATC-Guide}.

\subsection{Periods}\label{subsec:periods}
Paper~XXIX \cite{ATC-XXIX} studies the dependence on the price for objects which contain more than $L$-functions. A simple example shows what this means. A mixed Tate motive such as $H_1(\mathbb G_m,\{1,3\})$ has two rational structures, Betti and de Rham. With the loop around $0$ and the path from $1$ to $3$ as a Betti basis, and with $\dd x/x$ and the boundary in the basis $[3]-[1]$ on the other side, the comparison is the period matrix
\[
 \begin{pmatrix}2\pi\ii&\log3\\0&1\end{pmatrix}.
\]
Replacing $3$ by $5$ changes $\log3$ into $\log5$ and changes the extension of Galois representations, but no trace of Frobenius. So periods see extensions, which $L$-functions do not.

From an admissible price one constructs not only coefficients, but a category $M(\Q)$ of \emph{systems}: compatible families of Galois representations with Betti and de Rham structures over $\Q$ and period matrices at all places \cite[Thm.~9.2]{ATC-XXIX}. It contains the systems coming from the cohomology of varieties, but it might contain more, and what else it contains might depend on the price. Call a system \emph{common} if it occurs for every price under consideration, up to isomorphisms of the rational structures that carry one period matrix to the other at every place. Systems of geometric origin, like the one above, are common \cite[Prop.~149.1]{ATC-XXIX}. The main theorem concerns the rest.

\begin{theorem}[{\cite[Thm.~1.1]{ATC-XXIX}, abridged}]\label{thm:periods}
Take a nonempty family of admissible prices, and one of them as reference. There are an exhaustion of the reference category by increasing subcategories $\mathcal W_d$ (``windows''), a rational tensor comparison of the categories through the reference, and increasing lists of coordinates on the mixed part of $\mathcal W_d$, such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item at step $d$ a fraction at least $1-O(d^{-3})$ of these coordinates can be taken from systems of geometric origin, and on each such system the comparison preserves the entire period matrices and Galois actions;
\item if some reference system is not common, then restricting to common systems in the same windows lowers the transcendence degree of all complex periods of $\mathcal W_d$ by a fraction at least $d^{-C}$, for some $C>0$ and all sufficiently large~$d$.
\end{enumerate}
\end{theorem}

The theorem does not decide whether all systems are common; it says that a single missing system would show in the count of independent periods. It is not a statement about the uniqueness of the price or of the curve. Nor is (1) a statement that most \emph{systems} are geometric. The subcategories are chosen so that most coordinates come from extensions of two-dimensional modular representations, and the paper says explicitly that no lower bound for the proportion of objects follows. Two questions remain open there \cite[p.~840]{ATC-XXIX}: is every simple system common, and is every iterated extension of common simple systems common?

\subsection{Relation to the uniqueness of modular flats}\label{subsec:canonical}
The uniqueness of admissible prices is a question about tensors alone, and it is connected with ATG. By \cref{prop:admmod}, if there is only one homogeneous modular flat, then all admissible prices agree on rational tensors placed in a plane. For sites in general position in $\ell^2$ this would not be enough. Conversely, if there are several homogeneous modular flats, they might not come from admissible prices.
\section{Conclusion}\label{sec:conclusion}

Arithmetic tensor geometry asks how arithmetic can be encoded in the geometry of tensors. The arithmetic tensor curve asks how far arithmetic geometry itself can be recovered from that encoding. What is encoded is a number, the price of a placed tensor, which controls approximation at $2$ and at infinity. On the curve this number becomes the source of ranks and degrees. Bundles, sections and the group of motions come first, and the places of $F$ then appear as closed orbits on a space made from the sections.

Each of the three facts of \cref{subsec:ff} has a counterpart. For points as orbits these are the orbits of length $\log q_v$ with their local Weil groups. For zeros as eigenvalues it is the space of harmonic forms, with multiplicities, for all unitary coefficients. For positivity on the square it is the nonnegativity of ranks of section spaces on the curve and its powers, and of the energy obtained from their degrees. This last counterpart is the one that locates the zeros, and it does so relative to the case of Dedekind zeta functions, which is an input proved by other means. The passage to cuspidal representations rests in addition on the construction of $V_\pi$, which we have used as a black box.

The library \lean{gln} also begins with a tensor inequality and uses ranks, degrees and a flow, but it excludes zeros differently, by a one-sided prime bound in rank one and by a Hodge--Riemann sign in higher rank. In neither work is the self-adjoint operator used to locate the zeros.

On the side of ATG, admissibility implies modularity in the plane. Whether the converse holds, whether the admissible price is unique, and whether different prices give equivalent curves is not known.
\section*{Use of AI tools}
This work was carried out with AI tools under the author's direction. The reading of the sources, the derivations, the numerical checks and the drafting of this paper were done with Anthropic's Claude (Claude Opus~5.6, in Claude Code). OpenAI's Codex was also used for mathematical consistency checks and cross-checking references. The author is responsible for the content.

\begingroup\raggedright
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\providecommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\endgroup

\end{document}